\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}

\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\U}{\mathsf U}
\newcommand{\ind}{\mathbf 1}

\newcommand{\e}{\mathrm e}

\title{A Logarithmic-Seed Pseudorandom Generator for \\Ordered Width-Three Branching Programs at Constant Error}

\author{{Shiva Kintali}\footnote{Email: \texttt{shiva.kintali@gmail.com}\ \ \ \ \ Homepage: \href{https://shivakintali.github.io/}{\nolinkurl{shivakintali.github.io}}  }}

\date{November 19, 2026}

\begin{document}
\maketitle
\begin{abstract}
We construct a single explicit pseudorandom generator that works for every transition table of a length-\(T\), width-three binary branching program reading its input in the fixed order \(1,\ldots,T\). It uses \(O(\log(2T)\log(2/\varepsilon))\) uniform seed bits and preserves each program's acceptance probability to within \(\varepsilon\). At fixed error, the seed is logarithmic in \(T\). The proof reads the program backward, separates the transitions that merge states from the permutations, and uses sparse resampling to control products of permutations. Each term's error bound scales with the probability of the bit pattern it requires, up to a small additive error.
\end{abstract}

\noindent {\bf Use of AI}: The author discovered various parts of the proofs using Codex.

\section{Introduction}\label{sec:intro}

\subsection{Motivation and main result}

Fix an input to a polynomial-time randomized logspace algorithm.
After padding halting computations and allowing deterministic steps
to ignore their coin bit, we can view the computation as a walk
through \(T+1\) layers of configurations, with at most \(w\)
configurations per layer. Each new fair bit selects one of two
transitions, and the final configuration determines acceptance.
Here \(T\) and \(w\) are polynomially bounded in the input length.
A generator with an \(O(\log(2T)+\log(2w))\)-bit seed and additive
error less than \(1/6\) would let us distinguish acceptance
probabilities at most \(1/3\) from those at least \(2/3\) in
deterministic logspace. If transitions and generator coordinates are
computable in logspace, we can enumerate the seeds, simulate the
walk for each seed, and count accepting runs using logarithmic
workspace. OpenAI's logspace derandomization preprint gives a
deterministic numerical estimator for the acceptance probability on
each input~\cite[Theorem~1.2]{openai}. The generator problem asks for
one distribution of tapes that works across all transition tables
of a given length and width.

A length-\(T\) \emph{ordered binary branching program} has state sets
\(V_0,\dots,V_T\), a start state \(v_0\in V_0\), and an accepting
set \(A\subseteq V_T\). At step \(i\) the program specifies two maps
\(f_{i,0},f_{i,1}\colon V_{i-1}\to V_i\). On input
\(x=(x_1,\dots,x_T)\), it computes \(v_i=f_{i,x_i}(v_{i-1})\)
and returns \(B(x)=\ind_A(v_T)\), the indicator of \(v_T\in A\).
Every program reads the tape in the same order \(1,\dots,T\),
called the \emph{standard order}. Its width is \(\max_i |V_i|\).
A program of width at most three can be padded to have three states
per layer by assigning arbitrary outgoing transitions to the added
states and keeping the original transitions, start, and accepting set.
A run from the start stays in the original states, so padding
preserves \(B(x)\) on every tape. The rank of a map is the size
of its image. In a padded width-three program a map is
\emph{singular} if its rank is less than three. A permutation
program has bijective maps.

On two states the permutations commute, and each singular
transition sends both states to one state. On three states
the permutations form the noncommutative group \(S_3\), and a
rank-two transition merges two states while preserving a distinction
from the third. The generator must handle the interleaving of those
rank-two transitions with permutations.

Throughout, \(\F_2\) is the field with two elements, and \(\U_j\)
denotes a uniformly random element of \(\F_2^j\) or its law.
The symbol \(\oplus\) denotes
binary addition, applied coordinatewise to bit strings. A fair bit
is uniform on \(\F_2\), and \([E]\) denotes the indicator of a
statement \(E\). All logarithms are base two. The discrepancy
of a test \(f\) on a distribution \(X\) is
\(\left|\E f(X)-\E f(\U_T)\right|\). An ordinary
\(\varepsilon\)-pseudorandom generator (PRG) is a map whose output
on a uniform seed has discrepancy at most \(\varepsilon\) for every
program in the class. Its estimate is the fraction of seeds on which
the program accepts.

\begin{theorem}\label{thm:main}
For \(T\ge 1\) and \(0<\varepsilon\le 1/2\), there is an explicit map
\(G_{T,\varepsilon}\colon\F_2^s\to\F_2^T\) with
\[
 s=O\bigl(\log(2T)\log(2/\varepsilon)\bigr)
\]
such that every ordered binary branching program \(B\) of width at
most three satisfies
\[
 \bigl|\E B(G_{T,\varepsilon}(\U_s))-\E B(\U_T)\bigr|
 \le\varepsilon .
\]
The constant in the seed bound is absolute. The map can be chosen
using only \(T\) and \(b=\lceil\log(1/\varepsilon)\rceil\).
Given \(T\), \(b\), a seed, and an index \(i\in\{1,\dots,T\}\),
one can compute the \(i\)-th output bit in time polynomial in
\(T,1/\varepsilon\) and workspace \(O(s+\log(2T)+\log(2/\varepsilon))\).
\end{theorem}

For the same standard-order model, Meka, Reingold, and Tal
gave a seed bound of
\(\widetilde O(\log(T/\varepsilon))+O(\log T\log(1/\varepsilon))\),
where the tilde suppresses factors polynomial in
\(\log\log(T/\varepsilon)\)~\cite[Theorem~1]{mrt}.
Theorem~\ref{thm:main} removes that overhead at fixed error,
giving \(O(\log T)\) for arbitrary width-three transitions.
At inverse-polynomial error \(\varepsilon=T^{-\Theta(1)}\),
both bounds give \(O(\log^2 T)\).

At any fixed \(0<\varepsilon<1/2\), the seed order in
Theorem~\ref{thm:main} is optimal up to a constant factor.
Indeed, if the generator has fewer than \(T\) distinct outputs,
they span a proper subspace of \(\F_2^T\). Choose a nonzero
linear form \(x\mapsto\sum_{i=1}^T a_i x_i\) vanishing on that
subspace. A width-two program starts in state zero, adds \(a_i x_i\)
in step \(i\), and accepts in state zero. It accepts every generator
output and exactly half of the uniform tapes. Thus an \(s\)-bit
seed must satisfy \(2^s\ge T\).

For varying error, a nonuniform generator can use
\(O(\log(2T/\varepsilon))\) seed bits. After labeling the padded
layers by three fixed labels, there are three start choices, eight
accepting sets, and \(3^6\) choices of the two maps per layer. Thus
at most \(24\cdot 3^{6T}\) programs need to be fooled. Draw \(m\)
independent uniform tapes. For any fixed program, Hoeffding's
inequality bounds the probability that the empirical acceptance
fraction differs from its fair acceptance probability by more than
\(\varepsilon\) by \(2\exp(-2m\varepsilon^2)\). The chance of any
failure is at most \(48\cdot 3^{6T}\exp(-2m\varepsilon^2)\), which
is less than one for a sufficiently large \(m=O(T/\varepsilon^2)\).
Choose \(m\) to be a power of two, so a uniform seed can index a
successful list. The explicit construction in
Theorem~\ref{thm:main} uses a product of logarithms when precision
varies.

\subsection{Prior work and comparison}

\emph{Ordinary generators at small width.}
The classical Nisan and Impagliazzo--Nisan--Wigderson
constructions give seed \(O(\log(2T)\log(2Tw/\varepsilon))\)
for ordered binary width-\(w\) programs~\cite{nisan,inw}.
At width two, the small-bias observation credited to
Saks and Zuckerman gives seed \(O(\log(2T/\varepsilon))\)
\cite{bdvy,mrt}. The width-two decomposition of Bogdanov,
Dvir, Verbin, and Yehudayoff also treats programs that
read several bits per step~\cite{bdvy}. For width three,
Steinke, Vadhan, and
Wan obtained Fourier growth bounds and a generator with
seed \(\widetilde O(\log^3 T)\) at fixed error that tolerates
an unknown input order~\cite{svw}. Forbes and Kelley used the
Fourier bounds of Chattopadhyay, Hatami, Reingold, and Tal to
obtain \(\widetilde O(\log^2 T)\) seed at fixed error for
constant-width programs in unknown order~\cite{chrt,forbeskelley}.
Meka, Reingold, and Tal
improved the unknown-order seed length to
\(\widetilde O(\log T)\) at fixed error~\cite[Theorem~2]{mrt}.
Their standard-order construction uses relabeling and iterated
pseudorandom restrictions to control the number of layers
where transitions can merge states~\cite[Theorem~1]{mrt}.

\emph{Permutation and regular programs.}
Kouck\'y, Nimbhorkar, and Pudl\'ak gave short seeds for group
products and constant-width permutation programs. De and
Steinke obtained improved width dependence
using INW~\cite{knp,de,steinke}. The analysis of Braverman,
Rao, Raz, and Yehudayoff gives
\(O((\log w+\log\log T+\log(1/\varepsilon))\log T)\)
seed for regular programs. In the equal-width case, each
state after the first layer has two incoming edges counting
both labels~\cite{brry}.
For arbitrary-order permutation programs, Reingold, Steinke,
and Vadhan obtained Fourier-based bounds~\cite{rsv}.
For standard-order permutation programs, Cohen, Doron,
and Goldgraber give
\(O((\log(2w)+\log(2/\varepsilon))\log(2T))\)
seed~\cite{cdg}. We use their result as the permutation base
case of the generator. Doron and Hoza reduce fooling general
width-three programs to fooling width-six permutation programs
in the standard order. In the range of their theorem, the
permutation generator is used at error
\(\varepsilon^{C\log\log(T/\varepsilon)}\) for an absolute
constant \(C>0\), with an additional
\(\widetilde O(\log(T/\varepsilon))\) seed bits
\cite[Theorem~1.6]{doronhoza}. Our proof bounds events in the
backward scan and uses sparse resampling to handle the remaining
permutation products. This gives the same order of seed length
for general width-three programs as the Cohen--Doron--Goldgraber
bound gives for their permutation subclass.

\emph{Hitting sets and weighted estimates.}
A hitting-set generator guarantees at least one accepted output
for each program whose fair acceptance probability is above a
specified threshold. \v{S}\'{\i}ma and \v{Z}\'ak gave a
polynomial-time hitting-set construction for weakly oblivious
width-three programs at high acceptance probability, including the
standard-order case~\cite{simazak}.
Gopalan, Meka, Reingold, Trevisan, and Vadhan established
near-logarithmic seed length for width-three hitting, and
Krak obtained \(O(\log(2T/\varepsilon))\) seed at density
\(\varepsilon\)~\cite{gmrtv,krak3}. Krak also obtained
seed \(o(\log^2 T)\) for hitting ordered width-four
programs at fixed density~\cite{krak4}.
His analysis constructs a pointwise majorant of a state-visit
indicator for a width-three checkpoint class and combines it
with a Fourier bound~\cite[Theorem~8.1 and Proposition~8.2]{krak4}.
The pointwise bounds here approximate the acceptance indicator
from above and below and keep track of the probability of the
required bit pattern in each term.
Weighted PRGs can assign signed weights to their
outputs~\cite{bcg}.
For width three, Chen, Hoza, Lyu, Tal, and Wu obtained
seed \(\widetilde O(\log T\sqrt{\log(1/\varepsilon)}
+\log(1/\varepsilon))\) in that model~\cite{chltw}.
At inverse-polynomial error their weighted estimate uses
\(\widetilde O(\log^{3/2}T)\) seed bits.
The estimate in Theorem~\ref{thm:main} is the acceptance
fraction on uniformly drawn seeds. Its additive-error
bound applies to every acceptance probability.

\emph{Limits of simpler compositions.}
Meka and Zuckerman's group-product approach highlights
binary and ternary tests at width three. Lee and Viola
give limitations for XORs of small-bias sources
\cite{mz,leeviola}. Hoza, Pyne, and Vadhan analyze limits
of arguments that use only the spectral expansion of the
INW graphs~\cite{hpvlimits}, and Hoza and Shalunov give a
matching lower bound for such analyses on regular programs in
their stated parameter range~\cite[Corollary~1.5]{hozashalunov}.
Hoza and Lv consider XORs of independent INW tapes. For general
standard-order width-three programs, an error guarantee that
holds for every choice of expanders satisfying the prescribed
spectral bounds requires \(\Omega(\log^2 T)\) seed bits
\cite[Theorem~8]{hozalv}.
Our construction draws on the use of sparse pseudorandom
restrictions and noise in previous generators
\cite{gmrtv,hlv,mrt}. The added tape is masked, and
the analysis uses the structure of the surviving
\(S_3\) products together with the literal constraints
arising from singular transitions.

\subsection{Proof strategy and technical contributions}

\emph{A reverse scan with a sparse set of exceptions.}
Read the program backward by composing the accepting-set indicator
with the chosen maps in reverse order. On three states each
nonconstant Boolean predicate is a singleton indicator or its
complement. Its unique marked state is the state picked out by that
singleton. A permutation moves the mark, and a rank-two map
either makes the predicate constant or resets the mark to a state
prescribed by the map. A rank-one map always produces a constant
predicate. We account for rank-one maps first and stop the
remaining scan at a prefix with a bounded expected number of
potential terminations. A change of binary labeling then separates
the reverse evaluation into a degree-five baseline phase and
corrections indexed by gaps between consecutive selected rank-two
maps, with virtual endpoints at the scan boundaries.
A factorial-moment bound controls how many gaps carry a correction
or make the predicate constant. After accounting for long gaps,
truncated inclusion--exclusion gives pointwise bounds
\(F^-\le B\le F^+\) whose expectations under uniform input are close.

\emph{Coefficient bounds weighted by literal probabilities.}
Apart from a separately bounded remainder, the approximations
sum terms built from a conjunction of specified input bits, a
polynomial sign \((-1)^{P(x)}\) over \(\F_2\), and readouts
of permutation products on disjoint sets of coordinates.
Put \(\beta=\Theta(\log(2/\varepsilon))\).
If a term has coefficient \(a\) and a conjunction \(C\)
requiring a particular pattern on \(k\) distinct bits, then
the conjunction has fair probability \(q_C=2^{-k}\). We aim
to fool the term before multiplication by \(a\) to error
\(\eta q_C+\delta\). Its contribution to the error is then
at most \(|a|(\eta 2^{-k}+\delta)\), and the total error over
the terms is at most
\[
 \eta\sum |a|q_C+\delta\sum |a|.
\]
Section~\ref{sec:struct} bounds the weighted sum by
\(2^{O(\beta)}\) and the unweighted sum by
\(2^{O(\beta(\log(2T)+\beta))}\). Thus a much coarser error
\(\eta\) is affordable when it is multiplied by \(q_C\).
The weighted estimate uses the fact that a feasible gap record
has probability bounded below by an absolute constant once
the outer branch and the record's literals have been fixed.
This lets us charge the many possible gap locations by their
fair probabilities.

\emph{A sparse mask that preserves the needed accuracy.}
The output has the form \(S\oplus(M\odot Z)\). The sparse,
bounded-independence mask \(M\) selects the coordinates where
bits of \(Z\) are added to \(S\). The base tape \(S\) fools
degree-five phases to small additive error, and \(Z\) fools
permutation readouts multiplied by such phases. A word with few rotations
and few changes of reflection axis is determined by a short
list of affine forms. When the constituent words have few
such features in total, \(S\) controls the term. When they
have many, the mask selects enough positions for fair
resampling to contract the product of matrix coefficients
of the standard representation of \(S_3\). We use the mixed
permutation source to implement that resampling in
expectation. The mask estimate remains valid when conditioned
on selecting a short list of required literal positions.
This gives a discrepancy bound proportional to the fair
probability of the conjunction, up to the fine tape's
small additive error. Summing with the weighted coefficient
bound accounts for the noninvertible and permutation parts
of the program using the same distribution.

Section~\ref{sec:struct} derives the pointwise approximation
and the coefficient bound weighted by literal probabilities.
Section~\ref{sec:mainproof} constructs the generator and analyzes
its error on the two classes of terms from the reduction.
Section~\ref{sec:consequences} gives a small-bias result when
each layer offers a permutation and a rank-two map. It also extends
the main theorem to terminal tests that inspect affine forms of
the input together with the final state.
Appendix~\ref{app:primitives} proves the pseudorandom primitives
used in the construction.

\section{Reducing width-three programs to simpler tests}\label{sec:struct}

We bound the acceptance indicator above and below by functions
whose expectations under uniform input are close. Apart from a
remainder for long gaps, each bound is a sum of terms with three
factors. A conjunction specifies input bits, a sign encodes a
polynomial in the bits, and a product of matrix entries describes
the remaining permutations. The key estimate weights each term's
absolute coefficient by the fair probability of its conjunction.

\paragraph{Fourier expansion and small bias.}
For \(a\in\F_2^T\) write \(\chi_a(x)=(-1)^{a\cdot x}\). The
characters form an orthonormal basis under the uniform measure,
so \(f=\sum_a\widehat f(a)\chi_a\), where
\(\widehat f(a)=\E_{\U_T}[f(x)\chi_a(x)]\). The Fourier mass is
\(\|\widehat f\|_1=\sum_a|\widehat f(a)|\). A binary polynomial
phase is a sign \((-1)^{P(x)}\) with \(P\) a polynomial over
\(\F_2\) evaluated on bits. Degree refers to its multilinear
form, obtained by reducing \(x_i^2=x_i\).
A literal is a requirement \(x_i=b\). An indicator \(C\) of a
consistent conjunction on a set \(J\) of distinct coordinates
has mean \(2^{-|J|}\). Write \(e_i\) for the \(i\)-th coordinate
vector. Expanding the product
\[
 C(x)=\prod_{i\in J}\frac{1+(-1)^{b_i}\chi_{e_i}(x)}{2}.
\]
gives \(2^{|J|}\) distinct characters, each with coefficient
of magnitude \(2^{-|J|}\). Thus the Fourier mass is one,
including for the empty conjunction.
A \(\gamma\)-biased tape \(Y\) has \(|\E\chi_a(Y)|\le\gamma\) for
every nonzero \(a\). All those expectations are zero on fair bits.
The constant character has the same expectation under both laws,
so the Fourier expansion bounds the discrepancy of \(f\) by
\(\gamma\|\widehat f\|_1\).

Set
\[
 \beta=\lceil\log(512/\varepsilon)\rceil,\qquad
 \ell=\lceil\log(T+2)\rceil+\beta .
\]
The structural argument fixes a program and takes probabilities
under fair input. The \emph{physical coordinates} are the
original positions \(1,\dots,T\) of the tape. Indices of sites
in a reverse scan count instead in the order in which the scan
encounters them. Fixing a set of physical bits leaves the other
physical bits independent and fair.

Let \(S_3\) be the group of permutations of three labels.
Permuting the coordinates of \(\mathbb R^3\) preserves the plane
\(z_1+z_2+z_3=0\). Denote this action on the plane by \(\rho\).
It is the standard real representation, with the Euclidean inner
product. The transpositions act by reflections, and the cycles
of length three act by rotations through \(\pm 2\pi/3\). A group word
is an ordered product of permutations, with at most one
factor depending on each of its active physical coordinates.
Constant factors are allowed. A packet is a consecutive part
of a word in that product order. To normalize a group word
at a baseline bit assignment, change frames between its
positions so that every baseline choice becomes the identity.
A constant overall factor remains and can be absorbed into
the endpoint readout.

\begin{proposition}[Pointwise bounds with literal weights]\label{prop:struct}
The following bounds hold with \(A_0=2^{25}\).
Each program \(B\) has real-valued pointwise bounds
\(F^-\le B\le F^+\) with
\(\E_{\U_T}(F^+-F^-)\le 8\cdot 2^{-\beta}\).
Each \(F^\pm\) is a sum of terms
\begin{equation}\label{eq:term}
 a C(x)(-1)^{P(x)}
       \prod_{j=1}^m \langle u_j,\rho(G_j(x))v_j\rangle
\end{equation}
and a remainder \(R^\pm\) satisfying \(|R^\pm|\le V\), where \(V\)
is a sum of at most \(2^{A_0\beta}(T+1)\) conjunction indicators,
each of mean at most \(2^{-L}\), and
\(\E_{\U_T}V\le 2^{-\beta}\).
For each sum of terms the following bounds hold.
\begin{enumerate}
\item \(C\) is a conjunction indicator on at most \(A_0\beta\ell\)
      coordinates, \(m\le A_0\beta\), \(\deg P\le5\), and
      \(u_j,v_j\) are real unit vectors. The words use mutually
      disjoint active coordinates disjoint from the literals.
      Within each word, the active physical coordinates are
      monotone in product order.
\item Each word admits a partition into packets. When the bits
      outside all the active words are fixed, the phase factors
      into one sign function on each packet and a constant sign.
      With zero choices normalized to identity, each packet has
      at most one nonidentity rotation and at most three maximal
      runs of constant reflection axis after removing identities
      and cutting at rotations.
\item The sum of \(|a|\) over the terms is at most \(2^{A_0\beta\ell}\).
      Writing \(q_C=\E_{\U_T}C\), the sum of \(|a|q_C\) is at most
      \(2^{A_0\beta}\).
\end{enumerate}
Here \(L=\lceil\log(T+2)\rceil+4096\beta\) may be used.
\end{proposition}

Part~3 gives the two coefficient sums used in the error
calculation in the introduction. The proof below constructs
the bounds \(F^-\) and \(F^+\) from the reverse scan.

\subsection{Reverse state and rank-one transitions}

Fix a tape. Start with the terminal function \(\ind_A\) and compose
it backwards with the chosen maps. At the boundary before step
\(i\), the resulting predicate tells us whether the suffix accepts
from each possible state. After composing all the maps, evaluate
the predicate at \(v_0\) to get \(B(x)\).

Every nonconstant Boolean predicate on three labels has a unique
form \(c\oplus\ind_{\{j\}}\). Its value is \(c\) at two labels,
and \(j\) is the remaining label, called the mark. For a constant
terminal predicate, take \(F^-=F^+=B\), with the empty conjunction,
zero phase, and no permutation factors. A reverse permutation applies
its inverse to the mark and leaves \(c\) alone. For a rank-two
transition, write \(m_i\) for its missing output, \(d_i\) for
the output with two preimages, and \(q_i\) for the sole preimage of
its other output. Pulling back \(c\oplus\ind_{\{j\}}\) gives
\begin{equation}\label{eq:reverse}
 \begin{cases}
 c\text{ as a constant predicate},&j=m_i,\\
 (c\oplus[j=d_i])\oplus\ind_{\{q_i\}},& j\ne m_i.
 \end{cases}
\end{equation}
For example, let \(f(0)=f(1)=0\) and \(f(2)=1\), so that
\((m_i,d_i,q_i)=(2,0,2)\). If the marked state \(j\) is \(2\),
the pullback is constant. If \(j=1\), its preimage is \(\{2\}\),
so the mark becomes \(2\) and \(c\) stays the same. If \(j=0\),
its preimage is the complement of \(\{2\}\), so the mark
again becomes \(2\) and \(c\) flips. All further pullbacks
preserve a constant predicate.

A rank-one map sends every state to a fixed state. The scan can
stop when it encounters one, since only the value of the current
predicate at that image matters. Call a site eligible if either
map has rank one. Inspect at most the first \(\beta\) eligible sites
in reverse order. A branch specifies the first selected rank-one
map and its bit value, or records that every inspected site avoided
rank one. At an earlier eligible site there is at most one choice
that avoids rank one. Thus each nonempty branch fixes at most
\(\beta\) bits, and there are at most \(2\beta+1\) branches.
On a branch that encounters its first rank-one map, evaluate the
predicate already computed by the scan at that map's image.
On a branch that avoids every eligible site, evaluate at the
original start. If it avoids all \(\beta\) inspected sites and
there are more, assign zero to the lower bound and one to the
upper bound. Each inspected site has a rank-one choice with fair
probability at least \(1/2\), independently of the others.
Thus this case adds at most \(2^{-\beta}\) to the fair expectation
of the gap.

In each remaining reverse computation the rank-one eligible sites
before the selected rank-one map have fixed choices. Remove the
fixed physical coordinates by treating their maps as deterministic.
A singular site now offers either a permutation and a rank-two
map (\emph{optional}), or rank-two maps only (\emph{compulsory}).
A compulsory site may have its bit fixed by the branch. At an
unfixed compulsory site, the bit determines the type, meaning the
triple \((m_i,d_i,q_i)\), even if the two choices give the same triple.
An optional site has one fixed type and its bit
determines selection. Consecutive pure permutation sites form
pure words. Changing frames layer by layer makes each optional
permutation and one choice at each pure site identity. Compulsory
maps require no frame constraint. Physical literal values can be
read in the original bit convention. Reversing the program only
changes which inverse permutations are used for transport.
For the relabeling, if \(R\) names the states at a layer and
\(Q\) is the chosen permutation to the next layer, use
\(R\circ Q^{-1}\) to name the states there. In the new labels
\(Q\) acts as the identity. Repeat through each run of layers
with a chosen permutation. The two sides of a compulsory site
can be named separately.

\paragraph{Running example.}
Use the rank-two map \(f\) above at reverse sites \(1\) and
\(2\). At reverse site \(3\), use the rank-two map
\(g(0)=g(1)=1,\ g(2)=0\), whose triple is \((2,1,2)\).
All three sites are optional, with bit \(0\) choosing the
identity and bit \(1\) choosing the rank-two map. Take the
tape \((x_1,x_2,x_3)=(1,0,1)\) and the terminal accepting
set \(\{0\}\). The scan reads \(x_3,x_2,x_1\) at sites
\(1,2,3\), respectively. The pullbacks are
\[
 \underbrace{\ind_{\{0\}}}_{(c,j)=(0,0)}
 \xrightarrow{\text{site }1:\ f}
 \underbrace{1\oplus\ind_{\{2\}}}_{(c,j)=(1,2)}
 \xrightarrow{\text{site }2:\ \mathrm{id}}
 \underbrace{1\oplus\ind_{\{2\}}}_{(c,j)=(1,2)}
 \xrightarrow{\text{site }3:\ g}
 \underbrace{1}_{\text{constant}} .
\]
The first pullback flips \(c\) because it finds the mark at the
output of \(f\) with two preimages. The last pullback is constant
because \(2\) is missing from the image of \(g\).

\subsection{Stopping at bounded total hazard}

Continue tracking the mark after the predicate becomes constant.
In this auxiliary process, reset the mark to \(q_i\) at every
selected singular site, and transport it through all intervening
permutations. A \emph{potential death} is a selected site entered
with mark \(m_i\). Until the first potential death the auxiliary
mark agrees with the mark of the actual predicate. At that site
the actual predicate becomes constant. For a fixed prefix write
\(\Lambda\) for the expected number of potential deaths, including
those in the auxiliary process after the first.

A \emph{gap} \((p,i)\), with \(p<i\), occurs when \(p,i\) are
consecutive selected singular sites. Use a virtual initial selected
site \(0\), as well as a virtual selected site immediately after
the prefix. The latter never causes death. The gap starts with the
reset mark \(q_p\), or with the initial mark if \(p=0\). A gap
ending at a real site \(i\) is \emph{fatal} if the intervening
permutations transport its starting mark to \(m_i\). In the running
example, \((1,3)\) is a fatal gap. Site \(2\) is skipped, so its identity
choice leaves the mark \(q_1=2\) at the missing output \(m_3=2\).
In general, the endpoint choices, the interior skips, and the
intervening permutation words determine whether the gap is fatal.
A typed gap specifies the physical bit value at each unfixed
real endpoint. Two such specifications with different bit values
at a shared endpoint are incompatible.

\begin{lemma}[Stopping prefix]\label{lem:stop}
For every integer \(b\ge1\) there is a deterministic prefix of
singular sites with \(\Lambda\le8b+7\). If this prefix leaves
singular sites unprocessed, the fair probability of reaching its
end without a death is at most \(2^{-b}\).
\end{lemma}
\begin{proof}
In an interval of singular sites let \(H\) count the fatal typed
gaps with both endpoints in the interval, and set \(\lambda=\E H\).
Write \(H\) as a sum of event indicators. Pairs using disjoint bits
have zero covariance. Distinct overlapping gaps can occur together
only if one ends where the other starts and their endpoint bits
agree. Orient such a pair from the incoming gap to the outgoing
gap. For each incoming gap event \(A\), the possible outgoing gap
events \(B\) are disjoint, since each tape has at most one next
selected site and one type there. The sum of positive covariances
for this \(A\) is at most \(\sum_B\Pr(A\cap B)\le\Pr(A)\).
Summing over \(A\) counts each unordered pair at most once.
The individual variances sum to at most \(\lambda\), so
\(\operatorname{Var}H\le\lambda+2\lambda=3\lambda\).

Starting at the first singular site, close a chunk whenever its
sum of unconditioned potential-death probabilities reaches \(7\).
It has total hazard at most \(8\), since a site contributes at most
one. Only the first selected site in a chunk can have a preceding
selected site outside the chunk. Thus at most one potential
death is missed by counting only internal fatal gaps, which gives
\(\lambda\ge6\) in each closed chunk.
Chebyshev's inequality gives
\(\Pr[H=0]\le\operatorname{Var}(H)/\lambda^2\le3/\lambda\le1/2\).
Each internal gap starts from its reset mark, so internal counts
for disjoint chunks depend on disjoint bits. Surviving
\(b\) closed chunks therefore requires \(b\) independent
events of probability at most \(1/2\).
A virtual initial gap is excluded from these counts, so the
same proof applies when the initial mark is supplied by a leading
independent pure word. Keep the first \(b\) closed chunks if
available and otherwise keep the full sequence. An incomplete
last chunk has hazard less than \(7\). These facts give both
claims.
\end{proof}

Use the lemma with \(b=\beta\). If a death occurs in the prefix,
its constant value is the answer. If the scan reaches a proper
cutoff alive, use zero and one for the lower and upper bounds,
respectively. At a proper cutoff omit the pure word following
the last retained site.
When the entire singular sequence is processed, retain the
evaluation after the final pure word.

\subsection{Freezing pure words}

\paragraph{Minimum mass of an attainable product.}
Let independent factors take values in a finite group of size
\(N\), with every positive atom of each factor at least \(a>0\).
Start with the identity. If the current support is \(D\) and the
next factor has support \(E\), the new support is
\(\bigcup_{g\in E}gD\). Each translate has size \(|D|\), so the
size cannot decrease. If it is unchanged, all translates coincide,
and each new positive mass is a weighted average of old positive
masses. If the size grows, any point in the new support receives
at least \(a\) times the previous minimum positive mass from
one translate. There are at most \(N-1\) increases, so each
attainable product has mass at least \(a^{N-1}\).
For a normalized \(S_3\) word on fair bits, take \(N=6\) and
\(a=1/2\) to get \(1/32\). Fixed frame changes and fixed
boundary factors preserve this minimum.

A pure word is called diffuse if each mark can be sent to all
three states. If a diffuse word is followed by a singular site,
the site's potential-death probability is at least \(1/64\).
Indeed, conditional on the incoming mark of the word and on each
selected type at the site, the probability of landing on its
missing mark is at least \(1/32\). Selection has probability
at least \(1/2\). Thus the first prefix has at most
\(64(8\beta+7)+2\) diffuse words, allowing for boundary words.
Branch on their exact products, retaining those indicators as
factors, and replace the words by the specified constants.
These events depend on disjoint blocks of pure-word bits.
In each nonempty branch, bits outside those blocks and the
rank-one literals remain independent and fair.

A nondiffuse word is determined by two affine parities of its
physical bits. To see this, normalize its zero choices to identity
and track a witness mark with at most two possible final images.
Its attainable set is nested. Before its only possible growth,
every letter fixes the witness. After the site where the set
grows to a pair, all remaining letters preserve that pair.
The growth site contributes at most one arbitrary letter.
The bit at the growth site determines the initial member of the
pair. After that site, each optional transposition swaps the
two members or leaves both fixed. The final member is determined
by one affine parity. A second parity counts the chosen odd
permutations. Once the image of one label is specified, the two
possible orders of the other images have opposite signs. If the
attainable set is a singleton throughout, its image is fixed.
The two affine forms together are uniform on
an affine subspace of dimension at most two, so each attainable
product has probability at least \(1/4\). The letters of the
word before and after growth are in two stabilizers of order two
and have one reflection axis per stabilizer. The growth letter,
if nonidentity, contributes at most one further reflection run
or one rotation. This gives at most three reflection runs and
at most one rotation in such a word.

Branch also on the products of the leading and trailing pure
words, when present and not yet frozen. A leading word determines
the initial mark. A trailing word determines the final evaluation
state by inverse transport. These at most two indicators use
disjoint variables outside the residual singular computation.

The first stopping application bounded the number of diffuse
words through the hazard before their products were fixed.
Fixing a product determines how the corresponding word moves a
mark, so the potential-death probabilities can change from one
branch to another. The exceptional-gap moment estimate below
needs a bound on the hazard within each branch. Apply
Lemma~\ref{lem:stop} again with the fixed products and boundary
data to obtain that bound. At a proper second cutoff, discard the
unused pure words in the residual suffix and use zero and one again
if the mark is still alive. If the scan finishes the shortened
sequence, retain the evaluation or default
prescribed at its end. The two cutoffs contribute at most
\(2\cdot 2^{-\beta}\) in total, since branch probabilities sum to
one at each stage. A branch with no singular site requires only
the indicator of a single boundary permutation product, or a
constant.

\subsection{A baseline polynomial and exceptional gaps}

Work in one fixed branch with \(n\ge1\) remaining singular sites,
numbered in reverse order. Let \(G_i\) be the transport through
the pure word after site \(i\) and before \(i+1\), with \(G_n=1\).
Let \(L_i(j)=[j=d_i]\) for its actual type and \(L_{n+1}=L_n\).
Immediately before site \(i\), write the state bit as
\(z=c\oplus L_i(j)\), with \(j\) the current mark. The reason
for adding \(L_i(j)\) is that a live selection flips \(c\)
by precisely that bit. After the selection and the following
word, the new value is
\[
 (c\oplus L_i(j))\oplus L_{i+1}(G_iq_i)
 = z\oplus v_i,\qquad v_i=L_{i+1}(G_iq_i).
\]
Thus \(v_i\) is independent of the entering mark. On a skip,
\(c\) stays the same and the mark becomes \(G_i j\), so the
increment is \(L_i(j)\oplus L_{i+1}(G_ij)\). For \(i<n\), this last
expression has a common value \(t_i\) on the nonempty set
\[
 \{j:j\ne m_i,\ G_ij\ne m_{i+1}\}.
\]
The set excludes at most two of the three labels. If it has size
two, both maps \(j\mapsto L_i(j)\) and \(j\mapsto L_{i+1}(G_i j)\)
take the two different binary values. They either agree on both
labels or disagree on both. Put \(t_n=0\). The last skip has
increment zero since \(G_n=1\) and \(L_{n+1}=L_n\).

Use \(v_i\) on selections and \(t_i\) on skips as the
baseline increment. Each increment is a function of at most
five affine bits. These include the selection bit, at most one
bit for each of the types at \(i\) and \(i+1\), and the two
parities giving \(G_i\). A Boolean function on five arguments
is a sum over \(\F_2\) of point indicators, each a product of
at most five affine factors. Substituting the five affine bits
therefore gives a polynomial of degree at most five. After the
singular bits are fixed, the increment depends on one pure word.
The initial gauge
\(z_0=c_0\oplus L_1(J_0)\) has the same degree bound, with
\(J_0\) the fixed initial mark.

For a skip at \(t\), define its correction on every tape by
\(L_t(j_t)\oplus L_{t+1}(G_tj_t)\oplus t_t\), where \(j_t\)
is the auxiliary mark. Before a death, this is the difference
over \(\F_2\) between the actual and baseline increments.
The formula uses only the mark, so it still applies after death.
It vanishes when the entering and transported marks avoid the
two missing outputs. For a gap \((p,i)\), let \(r_{pi}\) be the
XOR of these corrections at the skipped sites \(p<t<i\).
A typed gap record specifies its endpoints, physical endpoint
values where variable, its correction bit, and its fatal bit.
Call a record exceptional if either of its last two bits is one.
Let \(H\) count the occurring exceptional records and \(\mu=\E H\).

\paragraph{Running example, continued.}
All transports \(G_i\) are identity. The state bit before
site \(1\) is \(z=0\oplus L_1(0)=1\). Selection there has
increment \(v_1=L_2(2)=0\), so \(z=1\) on entry to site \(2\).
For the skip at site \(2\), the two marks that avoid the missing
outputs are \(0\) and \(1\). On either of them,
\(L_2(j)\oplus L_3(j)=1\), since the outputs with two preimages
are \(d_2=0\) and \(d_3=1\). The baseline increment is therefore
\(t_2=1\). The actual mark is \(2\), for which
\(L_2(2)\oplus L_3(2)=0\). The baseline bit becomes zero
(sign \(+1\)), while the actual bit stays one (sign \(-1\)).
The gap record is
\[
 (p,i)=(1,3),\qquad (x_3,x_1)=(1,1),\qquad
 r_{13}=1,\qquad \text{fatal bit}=1 .
\]
The skipped choice \(x_2=0\) is implied by the gap. This record
is exceptional for both reasons in the definition. Its correction
restores \(z=1\) on entry to site \(3\), and the fatal pullback
returns the constant \(c=z\oplus L_3(2)=1\).

\begin{lemma}[Exceptional gap moments]\label{lem:moment}
In the second stopping prefix,
\[
 \mu\le4\Lambda,\qquad
 \E_{\U_T}\binom Hj\le \frac{(2\mu)^j}{j!}
 \quad(j\ge1),
\]
where expectations use the remaining fair branch bits.
\end{lemma}
\begin{proof}
Each gap with nonzero correction contains at least one skip
with nonzero correction. Such a skip has the missing mark
at its own site or transports the mark to the missing mark
at the next site. The entering mark at an optional site is
independent of its bit. Accordingly the probability of
skipping with the missing mark equals the probability of
selecting with that mark, which is the potential-death
probability at the site. These skips contribute at most
\(\Lambda\) in expectation. For the second event, if the next
site is optional, its missing mark is fixed and its independent
selection bit has probability \(1/2\) of making the transported
mark a potential death. If it is compulsory, the event already
implies a potential death for the chosen type. These skips
contribute at most \(2\Lambda\) in expectation. The last skip has
zero correction. Fatal gaps contribute \(\Lambda\), which
gives \(\mu\le 4\Lambda\).

Consider \(j\) distinct records that can occur together.
Their interiors use disjoint bits, and only adjacent records
can share a bit, at their common selected endpoint. There are
at most \(j\) shared bits. After fixing these bits to the
values prescribed by the records, the events depend on disjoint
bits and are independent. Each shared fair bit costs a factor
of two when comparing the joint probability with the product
of the individual probabilities, which counts its prescribed
value twice. Thus the joint probability is at most \(2^j\)
times the product. Other collections have joint probability
zero. Summing over unordered sets of \(j\) records and using
the expansion of \(\mu^j\) gives the bound, since each product
for distinct records occurs \(j!\) times in that expansion.
\end{proof}

\subsection{Pointwise bounds by subset inversion}

A gap is long if it skips more than \(L\) optional sites.
Discarding long records limits the skip conditions in a retained
gap to \(L\) literals. A long gap implies a run of \(L\)
consecutive optional skips in the singular-site order. There are at most
\(T+1\) such runs, each requiring \(L\) independent physical
literals. Write \(V_{\mathrm{br}}\) for this sum for the current
branch. Different pure intervals can lie between the literals.

Let \(Y(x)\) be the set of short exceptional records that occur
on tape \(x\). These records specify corrections to the baseline
and identify any fatal gaps. The cutoffs give a lower and an upper
Boolean output in each branch. Apply the following construction to
each output separately, with its prescribed survival default. Given
a proposed list \(D\), define \(g_D(x)\) by treating \(D\) as the
complete list of exceptions.
Start at \(z_0\). If \(D\) specifies a fatal gap ending at
\(i\), take the earliest such \(i\), with any fixed tie rule.
Add the baseline increments for sites before \(i\) and all
listed corrections ending at or before \(i\).
Return \(z\oplus L_i(m_i)\). The fatal map returns the constant
\(c\), and \(z=c\oplus L_i(m_i)\) just before that map when the
list is correct. The correction for the gap ending at \(i\)
is needed to recover this value of \(z\).
If \(D\) specifies no death, use the survival default
when there is a proper cutoff. Otherwise add all baseline
increments and listed corrections and return
\[
 z\oplus L_{n+1}(J_{\mathrm{end}})
    \oplus[J_{\mathrm{end}}=v_{\mathrm{eval}}],
\]
where \(v_{\mathrm{eval}}\) is the fixed final evaluation state.
The last occurring gap, possibly starting at the virtual
initial site, determines \(J_{\mathrm{end}}\).
Use zero for this terminal evaluation on a long last gap.
On arbitrary lists the rule still defines a Boolean function,
using the listed endpoint data when the list supplies a fatal
gap. Only lists contained in \(Y(x)\) contribute to the expansion
below. If no long gap occurs, \(Y(x)\) gives every correction
and the true first death, so \(g_{Y(x)}(x)\) is the desired
branch output by \eqref{eq:reverse}.

Take \(k=4096\beta\). To see the cancellation, fix a tape
with \(Y(x)=\{e_1,e_2\}\) and abbreviate \(g_D(x)\) by
\(g_D\). The four subset
contributions, in order from the empty set to the full set, are
\[
 \begin{aligned}
 &g_{\varnothing}
  +(g_{\{e_1\}}-g_{\varnothing})
  +(g_{\{e_2\}}-g_{\varnothing})\\
 &\qquad
  +(g_{\{e_1,e_2\}}-g_{\{e_1\}}-g_{\{e_2\}}+g_{\varnothing})
   =g_{\{e_1,e_2\}} .
 \end{aligned}
\]
The cancellation recovers the output for the full list using
terms that each test whether a specified subset occurs. We keep
only subsets smaller than \(k\) to limit how many records a term
names. The cancellation is still exact when fewer than \(k\)
records occur. On the remaining tapes, the \(k\)-th binomial
moment in Lemma~\ref{lem:moment} controls the mean error.

For each candidate record \(e\) write \(I_e(x)\) for its
indicator and let \(H'=|Y(x)|\). Define
\begin{align}
 Q(x)&=\sum_{|A|<k}\left(\prod_{e\in A}I_e(x)\right)
             \sum_{D\subseteq A}(-1)^{|A|-|D|}g_D(x),\label{eq:subset}\\
 W(x)&=(1+3^k)\binom{H'}k .\label{eq:remainder}
\end{align}
The outer sum ranges over sets \(A\) of candidate records.
The product of indicators is one exactly when \(A\subseteq Y(x)\).
If \(H'<k\), the coefficient on \(g_D(x)\) for \(D\subseteq Y(x)\)
is
\[
 \sum_{D\subseteq A\subseteq Y(x)}(-1)^{|A|-|D|}
   =(1-1)^{|Y(x)\setminus D|},
\]
with the power zero interpreted as one. Thus only \(g_{Y(x)}(x)\)
survives. If \(H'\ge k\), each inner sum for a set of size \(j\)
has absolute value at most \(2^j\), and there are \(\binom{H'}j\)
such sets. Using \(|g_{Y(x)}(x)|\le1\) gives
\[
 |Q-g_{Y(x)}|\le 1+\sum_{j<k}2^j\binom{H'}j
     \le (1+3^k)\binom{H'}k .
\]
For the last inequality, count pairs consisting of a \(k\)-set and
one of its \(j\)-subsets. Every \(j\)-set occurs in at least one
such pair, giving \(\binom{H'}j\le\binom{H'}k\binom kj\).
The sum of \(2^j\binom kj\) over \(j=0,\dots,k\) is \(3^k\).
For the lower output use \(Q-W-V_{\mathrm{br}}\), and for
the upper output use \(Q+W+V_{\mathrm{br}}\), using each
output's own \(Q\). These bounds follow from the error estimate
for \(Q\) and the fact that \(V_{\mathrm{br}}\ge1\) on a tape
with a long gap. On either side, replacing the cutoff output
by \(Q\) can cost \(W+V_{\mathrm{br}}\), and the subsequent
one-sided adjustment costs another \(W+V_{\mathrm{br}}\).
Thus the increase in width is at most \(4W+4V_{\mathrm{br}}\).
Since \(\mu\le 4(8\beta+7)\le60\beta\), the conditional
mean of \(4W\) is at most
\[
 4(1+3^k)\frac{(2\mu)^k}{k!}
 \le 4(1+3^k)(2\e\mu/k)^k
 \le 8(3/4)^k
 \le 2^{-\beta}.
\]
Here \(2\e\mu/k\le120\e/4096<1/4\).
For the final inequality use \((3/4)^4<1/2\) and \(k=4096\beta\).

Multiply the branch bounds by their branch indicators and sum.
Branches handled directly contribute their prescribed constant or
single permutation readout. The terms involving \(V_{\mathrm{br}}\)
give \(R^\pm\). Dropping the branch indicators gives
\(|R^\pm|\le V=\sum_{\mathrm{br}}V_{\mathrm{br}}\).
Each summand of \(V_{\mathrm{br}}\) fixes \(L\) distinct fair
bits, and there are at most \(T+1\) per branch. There are at most
\((2\beta+1)6^{64(8\beta+7)+4}\le 2^{3000\beta}\) branches,
since each frozen word has at most six possible products.
Consequently \(\E_{\U_T}V\le 2^{3000\beta}(T+1)2^{-L}
\le 2^{-\beta}\). Averaging the conditional bound on \(4W\)
over the branches adds at most \(2^{-\beta}\) to the mean width.
The two stopping applications and the rank-one cutoff add
at most \(3\cdot2^{-\beta}\) in total. Together with
\(4\E_{\U_T}V\), these give the stated upper bound
\(8\cdot2^{-\beta}\).

\subsection{Factoring the terms and bounding the coefficient sums}

The nonnegative expression \(\binom{H'}k\) in
\eqref{eq:remainder} expands as the sum of products of \(k\)
distinct record indicators. Consider one such product, or a
term in \eqref{eq:subset}. Omit any set of records whose
events cannot all occur on the same tape, since the corresponding
product of indicators is zero. This excludes, for example,
two distinct records for the same endpoints with differing
correction bits, even when their literals agree. For a surviving
term with a terminal evaluation, split by the last selected
site and its endpoint bit (if unfixed), or by the case of no
selection. Specifying a last site also specifies that all later
sites in the scan are skipped, so this is a disjoint partition
by literal conjunctions with at most \(2T+1\) cells.
Keep only cells that can occur with the named records. The
last gap gives zero on a long cell. In a short cell include
the last gap's product among those used by the term, using it
just once if it already appears in the records. Distinct gaps
that occur together have disjoint interiors and can share a
selected endpoint only.

For a real starting endpoint \(p\), put \(H_{pi}=G_{i-1}\cdots G_p\).
Write \(j_t\) for the mark on entry to site \(t\). In the gap,
\(j_{p+1}=G_pq_p\), \(j_{t+1}=G_tj_t\) at each skip, and
\(j_i=H_{pi}q_p\). The correction at skip \(t\) is
\(L_t(j_t)\oplus L_{t+1}(j_{t+1})\oplus t_t\).
In the XOR of these corrections each intermediate labeling
value occurs twice, leaving
\begin{equation}\label{eq:tele}
 r_{pi}=L_{p+1}(G_pq_p)\oplus L_i(H_{pi}q_p)
          \oplus \bigoplus_{p<t<i}t_t .
\end{equation}
For \(p=0\), the first term is \(L_1(J_0)\) and the mark
is obtained by starting at \(J_0\) and applying
\(G_1,\dots,G_{i-1}\). For the virtual final endpoint use
\(L_{n+1}\) and \(G_n=1\). These conventions include empty
skip lists.

Enumerate the values of \(H_{pi}\) for each gap used by the
term, including any extra terminal gap, and include the
corresponding product indicators. Once the
values and endpoint types are fixed, the fatal test and the
final mark are known. To require \(r_{pi}=b\), use
\((1+(-1)^b(-1)^{r_{pi}})/2\). On the corresponding product
event, substitute the specified value of \(H_{pi}\) into
\eqref{eq:tele} to obtain an exponent of degree at most five.
The first term on the right of \eqref{eq:tele} is a function
of one pure word and the adjacent types. The second is then
a function of the fixed group value and the endpoint types.
Each \(t_t\) is
local to a pure word and the adjacent types. The Boolean
output \(g_D\) is a constant or a binary phase converted to
a Boolean bit by the same identity. Upon expansion, the
product of signs is again one phase, as its exponent is the
sum over \(\F_2\). Conditional on the singular bits, these
phases factor across the constituent pure words.

The resulting group words consist of the at most \(k+1\)
named gap products and the frozen pure words from the two
boundaries and the first prefix. Their active coordinates
are disjoint from each other and from all selected literals.
Each pure word follows an interval of the reverse scan, and
each gap product composes its transports in scan order. Thus
the active physical coordinates within each word are monotone
in product order.
In a residual gap product, take one packet per constituent
nondiffuse word. Fixed intermediate factors only change
its frame, and hence conjugate the optional letters in the
normalized packet. Each packet has at most one nontrivial
rotation and at most three constant-reflection runs by the
nondiffuse description. The phase ignores the variables
of each frozen word, for which singleton packets suffice.
This includes the single product readout for a wholly
permutation computation.

\paragraph{Gaps, words, and packets.}
Consider a gap \((p,p+3)\) in the retained scan with real
endpoints. The endpoints are selected rank-two transitions,
and both intervening sites take their identity choices.
The arrows are the pure permutation words in reverse scan order.
When all three words remain variable, they give the three packets
of \(H_{p,p+3}=G_{p+2}G_{p+1}G_p\). The vertical bar illustrates
where a section can end. The proof of Lemma~\ref{lem:contraction}
counts features to place the cuts between packets, keeping each
packet's phase factor intact.
\[
 \begin{gathered}
 \underbrace{
 \mathrm{selected}\ p
 \xrightarrow{\ G_p\ }
 \mathrm{skipped}\ (p+1)
 \xrightarrow{\ G_{p+1}\ }
 \mathrm{skipped}\ (p+2)
 \xrightarrow{\ G_{p+2}\ }
 \mathrm{selected}\ (p+3)
 }_{\text{gap }(p,p+3)}\\[0.7ex]
 \underbrace{\boxed{G_p}\quad\boxed{G_{p+1}}}
             _{\text{schematic section}}
 \quad\big|\quad
 \underbrace{\boxed{G_{p+2}}}_{\text{next packet}}
 \qquad\text{(boxes denote packets).}
 \end{gathered}
\]

For a bounded group readout \(f\colon S_3\to[-1,1]\),
use the constant, the permutation sign, and the four entries
of \(\rho\) in an orthonormal basis \(e_1,e_2\) of the plane.
The three rotation matrices sum to zero, and the reflections
form a coset of the rotations, so their matrices also sum to
zero. Thus both the constant and sign are orthogonal to the
entries under uniform measure on \(S_3\). For the entries,
the average of \(\rho(g)uv^\top\rho(g)^\top\) over \(g\) commutes
with both a rotation by \(2\pi/3\) and a reflection. A matrix
commuting with this rotation is a linear combination of \(I\)
and rotation by \(\pi/2\). Commuting with the reflection forces
the second coefficient to vanish. The trace thus determines
the average as \(\langle u,v\rangle I/2\).
Taking \(u=e_b\) and \(v=e_d\) shows that the inner product of
the entries \(\rho_{ab}\) and \(\rho_{cd}\) is
\([a=c][b=d]/2\). The constant and permutation sign are
orthogonal to one another, so these six functions form an
orthogonal basis. Each matrix-entry function has norm \(1/\sqrt2\).
By Cauchy--Schwarz its expansion coefficient in \(f\) has
absolute value at most \(\sqrt2\). The constant and sign
coefficients have absolute value at most one. Absorb constants into \(a\)
and permutation signs into \(P\), since the sign of an
ordered product is the parity of its local signs. This
gives precisely \eqref{eq:term} and preserves its phase
factorization, since the local signs also factor over the
packets. There are at most \(k+1\) gap products and
\(64(8\beta+7)+4\le964\beta\) frozen words, so \(m\le5061\beta\).
The conjunction uses at most \((k+1)(L+2)+\beta\) literals,
counting both endpoints of each gap and the outer rank-one
literals. Since \(k+1\le4097\beta\) and \(L+2\le4097\ell\),
this is less than \(2^{25}\beta\ell\).

We next prove the weighted coefficient bound. Fix the
literals belonging to a feasible typed gap. Its remaining
event has conditional probability at least \(c_*=4^{-12}\).
If it starts at a selected real site, first fix \(G_p\) to
any value allowing that event, at probability at least
\(1/4\). The other steps in the gap contribute independent
pairs \((G_t,t_t)\) in \(S_3\times\F_2\), each with minimum
positive atom at least \(1/4\). Interior singular sites
are optional and skipped, so their types are fixed. The
last site's type is fixed by its literals. Given \(G_p\),
the final product of those pairs determines both the mark
and the correction in \eqref{eq:tele}. The minimum-mass argument
above applies with \(N=12\) and \(a=1/4\), so each attainable
product has probability at least \(4^{-11}\). Along with the
first choice of \(G_p\), this gives the claimed \(4^{-12}\).
For a virtual initial gap, the fixed initial mark replaces that
first choice.

For a set \(A\) of records that can occur together in the
fixed outer branch, let \(C_A\) be the conjunction of their
endpoint and skip literals. Given \(C_A\), the remaining tests
use disjoint sets of permutation bits, since any shared endpoint
has already been fixed. Each test then succeeds with probability
at least \(c_*\). Multiplying and using that joint occurrence
implies \(C_A\) gives
\[
 \Pr_{\mathrm{br}}[C_A]\le c_*^{-|A|}
     \Pr_{\mathrm{br}}\bigl[I_e=1\text{ for all }e\in A\bigr],
\]
where \(\Pr_{\mathrm{br}}\) is the fair law conditional on the branch. The
coordinates of \(C_A\) and the terminal cells are residual
bits, so their joint law within the branch is still the
uniform law. For any terminal partition, sum the probabilities
of its cells intersected with \(C_A\) before applying this
inequality. These intersections are disjoint and their
total probability is at most \(\Pr_{\mathrm{br}}[C_A]\). In \(q_C\),
the rank-one outer literals can only lower this sum. The
frozen-word indicators enter as group readouts, with
an expansion cost bounded by a constant per word.

For fixed \(A,D\) and a terminal cell, enumeration has at
most \(6^{k+1}\) cases. Expanding a bit test as a constant and
a phase has coefficient mass one, and each group readout has
coefficient mass at most \(2+4\sqrt2<8\). The resulting mass
per cell is at most \(6^{k+1}8^{5061\beta}\le2^{30000\beta}\).
To bound \(Q\) together with \(W\), allow \(2^{|A|}\) choices
per set of records and a common coefficient multiplier
\(2+3^k\le2^{8194\beta}\). The outer branch count is at most
\(2^{3000\beta}\), including branches handled directly.
For each tape, \(\binom Hj\) counts the sets of \(j\) distinct
exceptional records that occur together. Its expectation is
therefore the sum of the joint probabilities for those sets.
Using Lemma~\ref{lem:moment} gives a remaining bound
\[
 \sum_{j\le k} 2^j\E\binom Hj
 \le \sum_{j\ge0}\frac{(4\mu)^j}{j!}
 =\exp(4\mu).
\]
The probability conversion costs at most
\(c_*^{-k}=2^{98304\beta}\). Combining these bounds with
\(\mu\le60\beta\) gives \(\sum|a|q_C\le2^{150000\beta}\).
For the unweighted bound there are at most \(N=16(T+2)^2\)
candidate records and at most \(2T+1\) terminal cells per
choice of records. In place of the probability conversion
and moment estimate, use
\(\sum_{j=0}^k 2^j\binom Nj\le(1+2N)^k\).
Here \(\log(1+2N)\le8\ell\) and \(\log(2T+1)\le2\ell\).
Including the outer branches and the mass per cell gives
\(\sum|a|\le2^{80000\beta\ell}\). Both coefficient bounds and
the preceding remainder count fit the stated \(A_0\).
This proves Proposition~\ref{prop:struct}.

\section{The generator and its analysis}\label{sec:mainproof}

In the regime \(\beta\le\lceil\log(T+2)\rceil+10\), the output is
\begin{equation}\label{eq:output}
 X=S\oplus(M\odot Z),
\end{equation}
where \(\odot\) is coordinatewise multiplication. The mask
\(M\) selects positions at which \(Z\) is added to the
high-accuracy tape \(S\). The three tapes are independent
and depend only on the public parameters.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{0.07\linewidth}p{0.30\linewidth}p{0.29\linewidth}p{0.24\linewidth}@{}}
\hline
\textbf{Tape} & \textbf{Role} & \textbf{Precision or rate} &
\textbf{Seed bits} \\
\hline
\(S\) & Fools degree-five phases &
Discrepancy \(\alpha=2^{-E_0\beta\ell}\) & \(O(\beta\ell)\) \\
\(M\) & Marks resampling positions &
Rate \(p=2^{-\lceil\log\ell\rceil}\) & \(O(\beta\log(2T))\) \\
\(Z\) & \raggedright Fools permutation readouts with degree-five phases &
Discrepancy \(\xi=2^{-D_0\beta}\) & \(O(\beta\log(2T))\) \\
\hline
\end{tabular}
\end{center}

The error from \(S\) must withstand the larger, unweighted
coefficient sum. The error from replacing \(Z\) by a fair tape
is charged only when resampling the selected positions can make
the literal conjunction hold.
Its main contribution therefore uses the smaller, weighted sum.

For a term in \eqref{eq:term}, let \(\tau\) denote the
product after removing its coefficient \(a\), and let
\(q_C=\E_{\U_T}C\). The common goal for both cases below is
\begin{equation}\label{eq:termgoal}
 \bigl|\E\tau(X)-\E\tau(\U_T)\bigr|\le \eta q_C+\delta .
\end{equation}
The weighted coefficient bound allows \(\eta=2^{-c\beta}\)
for a sufficiently large absolute constant \(c\). The additive
error \(\delta\) must be small enough for the larger, unweighted
coefficient sum.
To obtain these two accuracies, count the rotations and the changes
of reflection axis in the permutation words. When this count
is small, a short list of parities and individual bits determines
the products, and \(S\) gives an additive error. When the count
is large, averaging over the bits selected by \(M\) contracts
the matrix products. In that case the main error is proportional
to \(q_C\) because the literal conjunction must be able to hold
on the resampled tape.

\subsection{Pseudorandom sources and parameters}

Given \(b=\lceil\log(1/\varepsilon)\rceil\), use target accuracy
\(2^{-b}\le\varepsilon\). With this choice \(\beta=b+9\) in
both regimes, so the evaluator needs only the integer \(b\).
For \(\beta>\lceil\log(T+2)\rceil+10\), use the
general INW bound from Appendix~\ref{app:inw} with width three
and error \(2^{-b}\). The logarithm \(\log(6T2^b)\) in that
bound is \(O(\beta)\) in this regime, so the seed length is
\(O(\beta\log(2T))\). The rest of this section treats
\(\beta\le\lceil\log(T+2)\rceil+10\).

The following source guarantees are proved in
Sections~\ref{app:trace} and~\ref{app:mixed} of the appendix.

\begin{lemma}[Trace small bias]\label{lem:trace}
For \(0<\gamma\le1\), there is an explicit \(\gamma\)-biased tape
of length \(T\) with seed
\(O(\log(2T)+\log(1/\gamma))\). Its coordinates are computable in
workspace of this order and time polynomial in these logarithms.
\end{lemma}

\begin{lemma}[Permutation readouts with polynomial phases]\label{lem:mixed}
Fix \(T,w\ge1\), an integer \(d\ge0\), and \(0<\zeta\le1\).
There is one explicit tape of length \(T\) that gives discrepancy
at most \(\zeta\) for every \(g(x)(-1)^{P(x)}\), where \(g(x)\)
is any complex readout of modulus at most one of the final state
of a standard-order width-\(w\) permutation program and
\(\deg_{\F_2}P\le d\). Its seed length is
\[
 O_d\bigl(\log(2T)(\log(2w)+\log(2/\zeta))\bigr).
\]
For \(w=1\), pure phases have a source with seed length
\(O_d(\log(2T)+\log(2/\zeta))\). Requested bits use polynomial
time in the seed length and \(\log(2T)\), and workspace linear in
the seed length plus \(\log(2T)\).
\end{lemma}

Use \(A_0=2^{25}\) from Proposition~\ref{prop:struct}.
Choose \(D_0=8(A_0+1)\) and write \(\xi=2^{-D_0\beta}\).
Split the uniform seed into three independent parts.
\begin{enumerate}
\item Let \(S\) be the pure degree-five phase generator
      of Lemma~\ref{lem:mixed}, with discrepancy
      \(\alpha=2^{-E_0\beta\ell}\) for an absolute
      constant \(E_0\) to be chosen.
\item Let \(M\) be the dyadic Bernoulli mask constructed below, with
      \(K\) large enough for Lemma~\ref{lem:contraction} and the
      estimate for literal constraints.
\item Let \(Z\) be the mixed source in Lemma~\ref{lem:mixed}
      for degree five, width \(6^{\lceil A_0\beta\rceil}\),
      and discrepancy \(\xi\).
\end{enumerate}

The selection rate satisfies \(1/(2\ell)<p\le1/\ell\).
The mask coordinates are \(K\)-wise independent
Bernoulli variables of mean \(p\), with \(K=O(\beta)\)
specified below. Such a mask uses \(O(K\log(2T))\) bits.
Choose the smallest field in the binary tower of
Appendix~\ref{app:trace} with size at least \(\max(T,1/p)\).
The seed gives \(K\) independent uniform field elements as the
coefficients of a polynomial of degree at most \(K-1\).
Evaluate it at \(T\) distinct field elements in the public binary
encoding of Appendix~\ref{app:trace}. Mark a coordinate when the
first \(\log(1/p)\) binary coefficients of the value are zero.
At any \(j\le K\) distinct labels, interpolation gives a polynomial
of degree less than \(j\) for each prescribed list of values.
The linear evaluation map is therefore onto, so its fibers have
equal size. The \(j\) field values are independent and uniform,
and applying the binary test to each gives \(j\) independent
Bernoulli bits of mean \(p\). The tower rounds the extension
degree up to the next power of two. Since \(1/p<2\ell\) and
\(\ell=O(\log(2T))\) in this regime, the field degree is
\(O(\log(2T))\).

A product of the \(m\) group readouts is a bounded permutation
readout of width at most \(6^m\). By Proposition~\ref{prop:struct},
each word uses its physical coordinates in monotone order.
Reading the tape in
standard order, store one partial product per word. Depending
on the word's order, append every new factor on the right or
prepend every new factor on the left. Fixed factors can be
absorbed into the neighboring updates or the terminal readout.
Multiplication by a fixed permutation is a bijection on the six
possible products, so each update is a permutation of the
stored states. The terminal readout multiplies the matrix
entries and has modulus at most one. Fixing coordinates or
translating the tape changes which of the permutation
updates is used.
Multiplying this readout by a degree-five phase still
falls within the tests for \(Z\). Multiplying it in
addition by a literal conjunction costs no extra
discrepancy, by the mass-one Fourier expansion of that
conjunction and closure of degree-five polynomials
under adding an affine form.

\paragraph{Rotations and changes of reflection axis.}
For a term in Proposition~\ref{prop:struct}, normalize
each group word at the all-zero baseline. Call each
nonidentity rotation a feature. Also count one feature
for each pair of consecutive reflections with different
axes within a run uninterrupted by rotations, ignoring
identities. Count over all \(m\) words. Re-normalizing at
any baseline \(s\) preserves both counts. More explicitly,
index the factors in the order in which they are applied, so
the product is \(g_n^{x_n}\cdots g_1^{x_1}\) in the zero
normalization. Write \(x_i=s_i\oplus y_i\) and
\(H_i=g_i^{s_i}\cdots g_1^{s_1}\), with \(H_0=1\) for this
calculation. The identity
\(g_i^{s_i\oplus y_i}=g_i^{s_i}g_i^{(1-2s_i)y_i}\)
lets us factor \(H_n\) out on the left. At site \(i\) the
new relative letter is
\(H_{i-1}^{-1}g_i^{1-2s_i}H_{i-1}\).
A rotation remains a rotation. Between consecutive
reflections separated only by identities, the change
of baseline frame is a power of the first reflection.
It fixes that reflection's axis and preserves equality
or inequality of the axes of the pair. In particular the
bound on the number of features within a packet persists.

\subsection{Terms determined by few affine forms}

Consider a term without its coefficient \(a\), and let
\(F\) be its feature count. Use the threshold \(F_0=C_0\beta/p\)
from Lemma~\ref{lem:contraction}.
If \(F\le F_0\), record one parity per constant-axis
run of reflections and one bit per nonidentity rotation.
For example, three consecutive optional copies of the same
reflection \(R\) contribute \(R^{x_i\oplus x_j\oplus x_k}\),
since \(R^2=1\). Keep this one parity and preserve the order
of the resulting reflection and rotation factors. These forms
determine every product.
If there are \(r\) rotations and \(F-r\) axis changes,
the number of reflection runs is at most \(m+r+(F-r)\).
Each word can start one run, and each later run begins after
a rotation or an axis change. Counting the rotation bits
as well gives at most \(m+2F\) forms.
Since \(F_0=C_0\beta/p\) and \(p>1/(2\ell)\), half the number
of forms is at most \(C_2\beta\ell\) for
\(C_2=\lceil A_0/2+2C_0\rceil\).
The product of readouts is a bounded function of
these forms, so its Walsh expansion on their formal
input bits has absolute mass at most
\(2^{(m+2F)/2}\) by Parseval and Cauchy--Schwarz.
Substituting the forms gives signed characters of the
physical bits, and combining repeated characters can only
decrease the coefficient mass. The conjunction has Fourier
mass one. Multiplying its expansion by the readout expansion
and the phase gives a linear combination of degree-five
phases with absolute coefficient sum at most
\(2^{C_2\beta\ell}\).

Condition on \(M\) and \(Z\). The remaining law in
\eqref{eq:output} is a fixed translate of \(S\).
Translation preserves the polynomial degree and the
uniform reference law. The discrepancy of this term
is at most \(\alpha\,2^{C_2\beta\ell}\), an additive
contribution to \eqref{eq:termgoal}.

\subsection{Terms with many features}

\paragraph{Contraction under a sparse mask.}
The terms with feature count above \(F_0\) are controlled by
resampling sufficiently many of their active positions.
We first bound the probability that the mask misses a given set.

\begin{lemma}[Empty-set bound]\label{lem:empty}
Let \(M_i\), for \(i\) in a set of size \(N_0\ge r\ge1\),
be \(2r\)-wise independent Bernoulli variables of mean
\(0<p\le1\).
Then
\[
 \Pr[M_i=0\text{ for all }i]\le (r/(N_0p))^r.
\]
\end{lemma}
\begin{proof}
For \(p=1\) the all-zero event is impossible. For \(0<p<1\),
put \(\psi_i=(M_i-p)/\sqrt{p(1-p)}\) and
\(\psi_A=\prod_{i\in A}\psi_i\). For two sets \(A,A'\) of
size at most \(r\), their union uses at most \(2r\) bits.
If \(A\ne A'\), some centered factor occurs only once in
\(\psi_A\psi_{A'}\), so the expectation is zero. If \(A=A'\), all
factors are squared and the expectation is one. This proves
orthonormality, including the empty product.
At the all-zero mask, \(\psi_A=v_A=(-\sqrt{p/(1-p)})^{|A|}\).
The random variable \(\sum_{|A|\le r}v_A\psi_A\) has
second moment \(D=\sum_{|A|\le r}v_A^2\) and equals \(D\)
at that mask. Hence the all-zero event has probability at
most \(1/D\). The terms with \(|A|=r\) give
\(D\ge\binom{N_0}{r}(p/(1-p))^r\ge(N_0p/r)^r\), as required.
\end{proof}

\begin{lemma}[Contraction from many features]\label{lem:contraction}
Consider a term with the word and packet properties of
Proposition~\ref{prop:struct}. Let \(M\) have \(K\)-wise
independent Bernoulli coordinates of mean \(0<p\le1\).
Fix \(D_0>0\) and an integer \(h_0\ge0\).
There are constants \(C_0,C_1\) depending only on \(D_0,A_0\)
such that the following holds.
If the total feature count exceeds
\(F_0=C_0\beta/p\) and \(K\ge h_0+C_1\beta\), then for
each baseline \(s\in\F_2^T\), except on a mask event of probability
at most \(\xi=2^{-D_0\beta}\), fair resampling of the
selected word coordinates gives
\[
 \left|\E\left[(-1)^P
        \prod_{j=1}^m\langle u_j,\rho(G_j)v_j\rangle
        \,\middle|\,\text{all outside-word bits}\right]\right|
 \le\xi .
\]
Here unselected word coordinates have their baseline
values, and the bound holds for every fixing of the
outside-word bits. The probability bound for the mask
continues to hold conditional on selecting any specified
at most \(h_0\) coordinates outside the words. The same
contraction estimate holds under fully fair word bits
with all outside-word bits fixed.
\end{lemma}

\begin{proof}
Take \(c_0=256(D_0+1)\), \(c_1=256\), and
\(n_0=\lceil c_0\beta\rceil\). We can take \(C_1=2(c_0+1)\)
in the statement, since \(C_1\beta\ge2n_0\).
We construct \(n_0\) disjoint sections and give each a criterion
for success under the mask. Two estimates then give the claim.
\begin{enumerate}
\item Even conditional on selecting any specified set of at most
      \(h_0\) outside-word coordinates, at least half the sections
      succeed with probability at least \(1-\xi\).
\item For each successful section, the ordered product of its
      signed, averaged packet matrices has operator norm at most
      \(1-1/128\), for every fixing of the outside-word bits.
\end{enumerate}

\emph{Choosing sections.}
Use the normalization at the fixed baseline \(s\).
At least half of the features are rotations or at least half
are changes of reflection axis. In the first case take all
rotations as representatives. In the second case, use the
graph whose edges are the pairs of consecutive reflections of
different axes counted by the feature definition. It is a
union of paths. Greedily choosing an edge removes at most
three edges, including the chosen one, so a matching contains
at least one third of the edges. Its pairs have disjoint spans
in the product order. There are at least \(F/6\) representatives
in either case. At most four representatives touch any packet.
For rotations there is at most one. For matched pairs there
are at most two internal axis changes among three reflection
runs and at most one pair across each boundary.

Let \(L_0=\lceil c_1/p\rceil\).
Within each word greedily close a section at the end of
the first packet at which at least \(L_0\) representatives
are fully inside it. The last packet adds at most four,
so a closed section contains at most \(L_0+3\) representatives.
At most one pair crosses each cut, and the unused end of each
word contains fewer than \(L_0\) representatives. If fewer
than \(n_0\) sections close, these three counts give at most
\((n_0+m)(L_0+4)\) representatives. This is at most
\((c_0+1+A_0)(c_1+5)\beta/p\). Thus
\(C_0=6(c_0+1+A_0)(c_1+5)\) ensures at least \(n_0\)
sections, and we keep \(n_0\) of them.

In a rotation section the witness set contains \(L_0\)
rotation positions. In a section of matched pairs, use
the first and last \(\lfloor L_0/2\rfloor\) pairs in an
ordered list of \(L_0\) pairs. Each pair uses two different axes,
so no axis accounts for more than half the endpoints in
either list. Choose the most frequent axis in the first list.
It accounts for at least one third of those endpoints. In
the last list at least half the endpoints have a different
axis, and one of the other two axes accounts for at least
one quarter of all endpoints in that list. The endpoints
with the two chosen axes give an early witness set and a
late witness set, each of size at least \(L_0/16\).
A section succeeds when the mask meets all its witness sets.

\emph{Probability that enough sections succeed.}
If fewer than half the sections succeed, at least
\(\lceil n_0/2\rceil\) disjoint witness sets were missed,
one from each of that many failing sections. There are at
most \(4^{n_0}\) choices, since there are at most \(2^{n_0}\)
ways to choose the failing sections used in the union and at
most two witness choices per section. Each such union has
size at least \(n_0 L_0/32\ge n_0\) and expected mask
count at least \(c_1 n_0/32\).
Conditional on selection of at most \(h_0\) specified
outside coordinates, the remaining mask variables are
\((K-h_0)\)-wise independent of the same mean. To see this,
adjoin the conditioned coordinates to any set of at most
\(K-h_0\) others and apply \(K\)-wise independence to their
joint assignment. Dividing out the probability of the
condition leaves the original product probability. Choose
\(K\ge h_0+2n_0\).
Lemma~\ref{lem:empty} with \(r=n_0\) and a union bound
give failure probability at most
\((128/c_1)^{n_0}=2^{-n_0}\le\xi\).

\emph{Operator norm of a successful section.}
Fix the outside-word bits and the mask. The word bits that
are resampled are independent. The sign factors over the
packets, so we can attach one sign to each packet matrix and
keep a constant sign outside the product.
For example, independent signed packet matrices \(A,B\)
satisfy \(\E[AB]=(\E A)(\E B)\) by linearity in the two
factors, with the order of multiplication preserved.
Applying this through the packets replaces their matrices
by their expectations. Each expected matrix has operator
norm at most one.
Within a normalized packet the word support includes identity
and each selected relative letter, by setting the other
random choices to their baseline values. Its minimum
positive probability is at least \(1/32\), by the support
growth calculation for \(S_3\). If a packet has a selected
rotation, use the identity and that rotation as two attainable
values. If it has two selected reflections with different axes,
use the two separate reflection values. Their relative product
is a nontrivial rotation in either case. The two signed matrices,
with either sign on each, have sum of operator norm
at most \(\sqrt3\). Factor out the first orthogonal matrix
and identify the plane with \(\mathbb C\). The norm reduces
to \(\big|1\pm\exp(\pm 2\pi\mathrm{i}/3)\big|\), whose
possible values are \(1\) and \(\sqrt3\). Extract probability
mass \(1/32\) from each of the two group values. Conditional sign averages
may be in \([-1,1]\), so convexity gives the same
bound on the extracted matrices. The whole packet
then has norm at most
\(1-(2-\sqrt3)/32\le 1-1/128\).

If a packet's selected nonidentity letters are reflections
on just one axis,
its signed expected matrix is \(aI+bR\), where \(R\)
is the reflection and \(|a|,|b|\le1/2\). The parity
of at least one fair selected reflection is fair,
which gives these bounds even with packet-dependent signs.
On the two perpendicular eigenspaces of \(R\) the
coefficients are \(a+b\) and \(a-b\), with total
absolute mass \(2\max(|a|,|b|)\le1\).
Identity-only packets are scalar contractions.
The norm of a product of two orthogonal line projectors is the
absolute inner product of unit vectors along their lines. For
two different reflection axes of \(S_3\), the angle between
the axes is \(60^\circ\). Choosing either eigenspace of each
reflection gives a line angle of \(30^\circ\) or \(60^\circ\).
Thus every corresponding projector product has norm at most
\(\sqrt3/2\).
Two consecutive nontrivial single-axis packets of
different axes therefore have joint norm at most
\(\sqrt3/2\) by expanding in these projectors.

A successful rotation section has a contracting packet.
A successful pair section either has a contracting
packet or contains two distinct nontrivial packet axes.
In the latter case take two consecutive nontrivial packets
with different axes, ignoring intervening scalar matrices.
Each successful section contributes a norm factor
at most \(1-1/128\).

\emph{Combining the estimates.}
All remaining factors have norm at most one. The words use
disjoint bits, so their signed readouts are also independent
under the fair resampling with the outside bits fixed. The
endpoint vectors have norm one. Consequently the absolute
mean in the lemma is bounded by the product of the section
norms, which, when at least \(n_0/2\) sections succeed, is at most
\[
 (1-1/128)^{n_0/2}\le \exp(-n_0/256)\le \xi
\]
by the choice \(c_0=256(D_0+1)\).
The probability estimate bounds the chance of the other masks
by \(\xi\), including under the stated conditioning.
Taking all word positions to be selected makes every section
succeed, which also proves the fair-input statement.
\end{proof}

\paragraph{Error on terms with literal constraints.}
Suppose \(F>F_0\). Contraction controls the word factors.
To use the weighted coefficient bound we must also count how
often the literal conjunction can hold. Let \(J\) be its set
of coordinates and \(q_C=2^{-|J|}\). Write
\(\mathcal M=\{i:M_i=1\}\) and \(H_J=|\mathcal M\cap J|\).
Since \(p|J|\le A_0\beta\), take
\(h_0=\lceil\max(6A_0,D_0,1)\beta\rceil=O(\beta)\). Then
\begin{equation}\label{eq:tail}
 \Pr[H_J>h_0]\le \xi .
\end{equation}
When \(h_0\le |J|\) and \(K\ge h_0\), each \(h_0\)-subset
of \(J\) is fully selected with probability \(p^{h_0}\).
The expected number of fully selected \(h_0\)-subsets is
\(\binom{|J|}{h_0}p^{h_0}\). If \(H_J\ge h_0\), the number
on that mask is at least one, so
\(\Pr[H_J\ge h_0]\le(\e p|J|/h_0)^{h_0}
\le 2^{-h_0}\le\xi\).
If \(h_0>|J|\), the event in \eqref{eq:tail} is impossible.
Fix \(K=h_0+\lceil C_1\beta\rceil\) as in
Lemma~\ref{lem:contraction}. For fixed \(M,Z\),
the translated conjunction has expectation at most
\(q_C+\alpha\) under \(S\). The absolute contribution from
\(H_J>h_0\) is therefore at most \(\xi(q_C+\alpha)\).

For a baseline \(S=s\), let \(D(s)\subseteq J\) consist
of the literal positions at which \(s\) disagrees with the
required pattern. The conjunction is zero unless
\(D(s)\subseteq\mathcal M\), because an unselected bit of \(X\)
retains its value in \(s\). For example, if the conjunction
requires \(x_1=0\) and \(x_7=1\) and both bits of \(s\) are
zero, coordinate \(7\) must be selected. Call the pair \(s,M\)
compatible when \(D(s)\subseteq\mathcal M\) and \(H_J\le h_0\).
In particular \(|D(s)|\le h_0\) on compatible pairs.
For each such pair, compare the expectation of \(\tau\)
with its expectation after replacing \(Z\) by a fair tape.
For fixed \(s,M\), each input
coordinate is a constant, a bit of \(Z\), or its complement.
These substitutions preserve permutation readouts and polynomial
degree. The conjunction remains a literal test or a constant,
so the mixed-source guarantee bounds the difference by \(\xi\).
This comparison applies to the whole term, including \(C\).
Under the fair replacement, then fix the selected bits outside
the words. This also fixes \(C\). For a mask satisfying
Lemma~\ref{lem:contraction}, the conditional mean of the term
has absolute value at most \(\xi\). For a failing mask it has
absolute value at most one. All literal positions lie outside
the words. Thus conditioning on \(D(s)\subseteq\mathcal M\)
for \(|D(s)|\le h_0\) uses up at most \(h_0\) coordinates of
the mask's independence, leaving the \(2n_0\) required by the
contraction proof. The conditional failure probability is at
most \(\xi\), which also bounds the conditional probability of
failure together with \(H_J\le h_0\).

The probability of a compatible pair is bounded by
\begin{align}
 \sum_{\substack{D\subseteq J\\ |D|\le h_0}}
          \Pr[D(S)=D]\,p^{|D|}
 &\le (q_C+\alpha)(1+p)^{|J|}\nonumber\\
 &\le (q_C+\alpha)\exp(A_0\beta).\label{eq:compatible}
\end{align}
Each mismatch set specifies one exact pattern on \(J\), so
its probability under \(S\) is at most \(q_C+\alpha\).
Independence of \(S\) and \(M\) lets us multiply by \(p^{|D|}\),
the probability of \(D\subseteq\mathcal M\). The same sum
multiplied by \(\xi\) bounds the probability of compatible
pairs with failing masks, by the conditional failure estimate.
The table records the contributions. Its last two rows use
the fair replacement for \(Z\).

\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{0.41\linewidth}p{0.55\linewidth}@{}}
\hline
\textbf{Case} & \textbf{Bound on the absolute contribution} \\
\hline
\(H_J>h_0\) &
At most \(\xi(q_C+\alpha)\), by \eqref{eq:tail} and the
conjunction bound under a translate of \(S\). \\
\(H_J\le h_0\), with an unselected mismatch &
Zero, since the conjunction cannot hold. \\
Compatible mask that contracts after fair resampling &
At most \(\xi\) times the probability of a compatible pair, by contraction. \\
Compatible mask that fails to contract after fair resampling &
At most \(\xi\) times the bound in \eqref{eq:compatible},
by the conditional failure probability. \\
\hline
\end{tabular}
\end{center}

For compatible pairs, replacing \(Z\) by a fair tape costs
at most \(\xi\) times their probability, across both of the
last two rows together. Including this replacement error, the
absolute expectation under \(X\) is at most
\(\xi(q_C+\alpha)(1+3\exp(A_0\beta))\).

Under fully fair input the conjunction is independent of
the word bits. Fix all outside bits and use the full
resampling estimate of Lemma~\ref{lem:contraction}.
The absolute expectation is at most \(q_C\xi\).
In particular the discrepancy of the full term,
before multiplying by \(|a|\), is at most
\begin{equation}\label{eq:highdisc}
 5\,\exp(A_0\beta)\,\xi\,(q_C+\alpha).
\end{equation}
This gives the probability-weighted term in \eqref{eq:termgoal}
and an additive error proportional to \(\alpha\).

\subsection{Summing the errors and evaluating the source}

The low-feature discrepancy summed over either pointwise
bound is at most \(2^{(A_0+C_2)\beta\ell}\alpha\).
The high-feature discrepancy is at most
\[
 5\exp(A_0\beta)\,\xi
       \bigl(2^{A_0\beta}+\alpha\,2^{A_0\beta\ell}\bigr)
\]
by \eqref{eq:highdisc} and Proposition~\ref{prop:struct}.
The fine tape also implies
\[
 \E_X V\le\E_{\U_T}V+\alpha\,2^{A_0\beta}(T+1).
\]
Indeed, for fixed \(M,Z\) each constituent literal
indicator is tested on a translate of \(S\) and has
Fourier mass one. Use \(E_0=A_0+C_2+2\), with \(C_2\)
from the low-feature bound. The low-feature error is
then at most \(2^{-\beta}\). Since \(\log(T+1)\le\ell\)
and \(\beta\ge1\), we have
\(2^{A_0\beta}(T+1)\le 2^{(A_0+1)\beta\ell}\),
so the extra error on \(V\) is also at most \(2^{-\beta}\).
This choice also gives \(\alpha 2^{A_0\beta\ell}\le1\).
The high-feature bound is then at most
\(10\cdot 2^{-(D_0-(1+\log\e)A_0)\beta}\le2^{-\beta}\)
by the choice \(D_0=8(A_0+1)\).

Since \(|R^\pm|\le V\), the discrepancy of either remainder is
at most \(\E_XV+\E_{\U_T}V\le3\cdot2^{-\beta}\).
Thus
\[
 |\E_X F^\pm-\E_{\U_T}F^\pm|\le5\cdot2^{-\beta}.
\]
For the upper estimate, \(\E_X B\le \E_X F^+\), which is
at most \(\E_{\U_T}F^++5\cdot2^{-\beta}\). The fair gap
from Proposition~\ref{prop:struct} bounds
\(\E_{\U_T}F^+-\E_{\U_T}B\) by \(8\cdot2^{-\beta}\).
Applying the same reasoning to the lower bound \(F^-\) gives
\[
 |\E_X B-\E_{\U_T}B|\le13\cdot2^{-\beta}<2^{-b}\le\varepsilon .
\]
The fine source uses \(O(\beta\ell)\) bits. The mask uses
\(O(\beta\log(2T))\) bits. The logarithm of the permutation
width and the logarithm of the inverse discrepancy for
\(Z\) are both \(O(\beta)\), so \(Z\) also uses
\(O(\beta\log(2T))\) bits. In this regime
\(\ell=O(\log(2T))\), giving the claimed bound. To compute
one output coordinate, evaluate that coordinate of each of
the three tapes and form the bit in \eqref{eq:output}.
The phase sources use a constant number of trace evaluations
and, for \(Z\), a coordinate of the INW base tape. Trace
evaluation uses repeated squaring in the binary field tower.
The mask uses \(K\) steps of Horner's rule in its field.
The INW evaluation follows one path down the recursion,
retaining the current seed as described in Appendix~\ref{app:inw}.
The field encodings and intermediate INW seeds have length
at most linear in the seed length plus \(\log(2T)+b\).
The field arithmetic uses workspace linear in the encoding
length by Appendix~\ref{app:trace}. The coordinate evaluator
also stores the current INW seed and loop and coordinate
counters of logarithmic length. The running time is polynomial
in the seed length and \(\log(2T)+b\). These estimates give
the workspace and time bounds of
Theorem~\ref{thm:main}, including the high-precision regime,
which uses just the INW evaluation.

\section{Extensions}\label{sec:consequences}

\begin{corollary}[One permutation and one rank-two map per layer]
\label{cor:optional}
There is an absolute constant \(C\) such that, for \(T\ge1\) and
\(0<\varepsilon\le1/2\), every
\(2^{-C\log(T+2)\log(2/\varepsilon)}\)-biased tape of length \(T\)
fools every standard-order binary program on three states per
layer in which one bit choice at each layer applies a permutation
and the other applies a rank-two map, with error at most
\(\varepsilon\).
\end{corollary}
\begin{proof}
Normalize the permutation choices to identity as in
Section~\ref{sec:struct}. Each site of the reverse scan is
optional and has a fixed rank-two type \((m_i,d_i,q_i)\).
The construction of \(F^\pm\) uses a single branch, since there
are neither rank-one choices nor pure permutation words to
condition on. All transports \(G_i\) are identity, and every
baseline increment chooses between two constants using just the
site's input bit. It is therefore affine, as is any sum of such
increments over \(\F_2\).

Each gap record specifies a conjunction of its endpoint and
skip literals. Once those literals hold, the fatal bit and
correction bit are determined by the fixed starting mark and
the identity transports. Thus its indicator is either zero or
the indicator of that conjunction. For each proposed set of
records \(D\) in \eqref{eq:subset}, the named corrections and
the first named death are fixed. When \(g_D\) uses a terminal
evaluation, the cell fixing the last selected site also fixes
the final mark \(q_p\) for that site \(p\). On the cell with no
selection the final mark is the initial mark. Consequently
\(g_D\) is an affine bit or a constant on each applicable
cell. An affine bit \(P(x)\), as a real-valued function, equals
\((1-(-1)^{P(x)})/2\). Multiplying by a conjunction gives Fourier
mass at most one, since multiplication by an affine phase
permutes the Fourier characters up to signs. This bound
also covers constant bits and the empty conjunction.

Let \(N\) be the number of candidate short exceptional records.
The endpoints and the finitely many flags give \(N=O((T+2)^2)\).
The terms of \eqref{eq:subset}, including the at most \(T+1\)
terminal cells, contribute at most
\((T+1)\sum_{j=0}^{k-1}\binom Nj 2^j\) to the Fourier mass.
The correction \(W\) contributes at most
\((1+3^k)\binom Nk\), since each product of record indicators is
a conjunction or zero. The long-gap correction is a sum of
at most \(T+1\) conjunction indicators. Since
\(\sum_{j=0}^{k-1}\binom Nj 2^j\le(1+2N)^k\) and
\(\binom Nk\le(N+1)^k\), the Fourier mass of either bound
is at most \(2^{A\beta\log(T+2)}\) for an absolute constant
\(A\), using \(k=4096\beta\).

Take \(C=6(A+1)\). Since \(\log(T+2)\ge1\) and
\(\beta=\lceil\log(512/\varepsilon)\rceil
\le6\log(2/\varepsilon)\), the bias times this Fourier mass
is at most \(2^{-\beta}\). By the Fourier discrepancy bound in
Section~\ref{sec:struct}, both \(F^+\) and \(F^-\) have
discrepancy at most \(2^{-\beta}\). The pointwise inequalities
and their uniform mean gap give discrepancy at most
\(9\cdot2^{-\beta}<\varepsilon\) for the acceptance indicator.
\end{proof}

\begin{samepage}
\begin{corollary}[Additional affine readouts]\label{cor:affine}
Fix \(T\ge1\), an integer \(r\ge0\), and \(0<\varepsilon\le1/2\).
Let \(v_T(x)\) be the final state of a standard-order binary
program of width at most three, and let \(L=(L_1,\ldots,L_r)\)
be a list of affine forms on the same input \(x\in\F_2^T\).
There is a single explicit generator that fools every Boolean
test \(\psi(v_T(x),L(x))\) to error \(\varepsilon\) with seed
\[
 O\bigl(\log(2T)(\log(2/\varepsilon)+r)\bigr).
\]
The generator depends only on \(T,r,\varepsilon\).
\end{corollary}
\end{samepage}
\begin{proof}
First fool signed endpoint indicators \(\chi B_v\), where
\(B_v(x)=[v_T(x)=v]\) and \(\chi(x)=(-1)^{a\cdot x}\)
for any \(a\in\F_2^T\). Use internal accuracy \(\tau\) and
write \(u=2^{-\lceil\log(512/\tau)\rceil}\).
In the sparse-mask regime, use the source of
Section~\ref{sec:mainproof} at that accuracy. Apply
Proposition~\ref{prop:struct} to \(B_v\) to obtain \(F^\pm\).
Multiplying a term of either bound by \(\chi\) adds a linear
form to its phase. After the outside-word bits are fixed,
the parity factors over the packets, so all the term estimates
still apply. The signed remainder satisfies
\(|\chi R^\pm|\le V\). The estimates in
Section~\ref{sec:mainproof} therefore bound the discrepancy
of each of \(F^\pm\) and \(\chi F^\pm\) by \(5u\).

Let \(H=(F^++F^-)/2\). Pointwise,
\(|\chi H-\chi B_v|\le(F^+-F^-)/2\), and \(\chi H\) has
discrepancy at most \(5u\) by averaging the two signed
estimates. The mean of \(F^+-F^-\) is at most \(8u\)
under fair input and at most \(8u+10u=18u\) under the source,
by the two unsigned estimates. The discrepancy of \(\chi B_v\)
is thus at most \(5u+(8u+18u)/2=18u\le\tau\).

In the high-precision regime, use the general INW construction
from Appendix~\ref{app:inw} at width six and accuracy \(\tau\).
For \(N\) the least power of two at least \(T\), take the
expansion bound \(\lambda\le\tau/(6N)\). The width-six program
stores the original state and a bit accumulating \(a_i x_i\)
over \(\F_2\) at step \(i\). With final parity bit \(z\) and
final program state \(v'\), its terminal readout is
\((-1)^z[v'=v]\). The acceptance bound
for every terminal set gives total variation distance at most
\(\tau\) between endpoint laws, so this signed readout has
discrepancy at most \(2\tau\). The constant change in width
preserves the seed bound \(O(\log(2T)\log(2/\tau))\) in this
regime. In both regimes the generator depends only on \(T\)
and the internal accuracy, and fools every signed endpoint
indicator with discrepancy at most \(2\tau\).

For each final state \(v\), write \(h_v(y)=\psi(v,y)\) on the
formal cube \(\F_2^r\). Its Walsh expansion gives the pointwise
identity
\[
 \psi(v_T(x),L(x))
 =\sum_{v}\sum_{a\in\F_2^r}
     \widehat h_v(a)\,B_v(x)(-1)^{a\cdot L(x)} .
\]
Here \(a\cdot L(x)\) is affine in \(x\), so its phase is a
parity times a constant sign. The identity holds for arbitrary
affine forms, including dependent forms, because the expansion
is performed on the formal cube before substitution.
Parseval and Cauchy--Schwarz give
\(\sum_a|\widehat h_v(a)|\le 2^{r/2}\).
Summing over at most three states bounds the discrepancy by
\(6\cdot2^{r/2}\tau\).

Take \(\tau=2^{-b_\star}\), where
\(b_\star=\lceil\log(1/\varepsilon)\rceil+\lceil r/2\rceil+3\).
Then \(6\cdot2^{r/2}\tau\le\varepsilon\). The seed length is
\(O(\log(2T)(1+b_\star))\), which is the claimed bound.
The coordinate evaluator is the corresponding evaluator from
Section~\ref{sec:mainproof} or Appendix~\ref{app:inw} at
this public precision.
\end{proof}

\appendix
\section{Proofs for the pseudorandom primitives}\label{app:primitives}

\subsection{Trace small bias and finite-field arithmetic}\label{app:trace}

\begin{proof}[Proof of Lemma~\ref{lem:trace}]
Use the trace construction of Alon, Goldreich, H{\aa}stad,
and Peralta~\cite{aghp}. Given \(b_\gamma=\lceil\log(1/\gamma)\rceil\),
let \(r\) be the least positive power of two with
\(r\ge\lceil\log T\rceil+b_\gamma\). Then \(2^r\ge T/\gamma\)
and \(r=O(\log(2T)+\log(1/\gamma))\).
In the field \(K=\F_{2^r}\), sample independent uniform
\(a,b\in K\) using \(2r\) seed bits and set
\(Y_i=\operatorname{Tr}_{K/\F_2}(ab^{i-1})\), with \(b^0=1\).
For a nonempty set \(I\) of coordinates, put
\(P_I(z)=\sum_{i\in I}z^{i-1}\). This polynomial is nonzero
because its exponents are distinct, and its degree is at most
\(T-1\). The parity on \(I\) is
\(\operatorname{Tr}_{K/\F_2}(aP_I(b))\). If \(P_I(b)\ne0\),
then conditional on \(b\) the product \(aP_I(b)\) is uniform
in \(K\). Its trace is fair because the absolute trace is a
nonzero binary linear form, as shown below. If \(P_I(b)=0\),
the parity is zero. Thus the parity bias equals the root
probability, which is at most \((T-1)/2^r\le\gamma\).

\paragraph{An explicit binary field tower.}
Start with \(K_0=\F_2\) and \(u_0=1\). At stage \(j\) the
element \(u_j\in K_j\) has absolute trace one. The map
\(y\mapsto y^2+y\) on \(K_j\) is binary linear and has
kernel \(\{0,1\}\). Its image has trace zero because squaring
permutes the summands of the absolute trace, so
\(\operatorname{Tr}(y^2)=\operatorname{Tr}(y)\). Since the
trace is nonzero, its kernel has the same size as this image.
Consequently \(z^2+z+u_j\) has no root in \(K_j\). Form the
quadratic field \(K_{j+1}=K_j[z]/(z^2+z+u_j)\) and let
\(z_j\) denote the residue class of \(z\). Its conjugate over
\(K_j\) is \(z_j+1\). The relative trace sends
\(a_0+a_1z_j\) to \(a_1\), so
\(u_{j+1}=u_jz_j\) has absolute trace one by transitivity.
This proves the induction and gives \([K_j:\F_2]=2^j\).

Represent an element \(a_0+a_1z_j\) by the two coefficient
blocks for \(a_0,a_1\), starting with one bit at level zero.
The encoding of \(u_{j+1}\) has blocks \(0,u_j\), so it is
available directly in this representation. Addition is
coefficientwise. From \(z_j^2=z_j+u_j\) the product of
\(a_0+a_1z_j\) and \(b_0+b_1z_j\) has coefficient blocks
\[
 a_0b_0+u_j(a_1b_1),\qquad
 a_0b_1+a_1b_0+a_1b_1 .
\]
This uses at most five half-size multiplications, performed
one at a time, and a linear amount of other work. At each
recursive level the workspace is linear in the operand length,
so the total is \(O(r+r/2+\cdots)=O(r)\).
The time recurrence is \(t(r)\le5t(r/2)+O(r)\), which is
polynomial in \(r\). To evaluate \(Y_i\), compute the power
by repeated squaring using \(O(\log(2T))\) field multiplications,
multiply by \(a\), and apply successive relative traces.
The coordinate counter fits in \(O(r)\) bits, giving the
claimed time and workspace bounds.
\end{proof}

\subsection{INW construction and bounds}\label{app:inw}

Let \(N=2^h\) be the least power of two at least \(T\).
We use the INW recursion~\cite{inw} with a spectral bound
\(0<\lambda\le1\) at every level. At height zero, the seed
has two bits and the output is its first bit, so the
one-bit output is exactly fair. Given a height-\(i\) seed
\(u\in\F_2^{r_i}\) and a neighbor label \(a\), define
\[
 G_{i+1}(u,a)=G_i(u)\,\Vert\,G_i(H_i(u,a)),
\]
where \(\Vert\) denotes concatenation and \(H_i(u,a)\) is
the neighbor obtained with label \(a\). The norm of the
neighbor transition operator on mean-zero functions is at
most \(\lambda\). Both child seeds are marginally uniform
when \(u,a\) are independent and uniform, by regularity of
the walk.

\paragraph{Neighbor labels and coordinate evaluation.}
For even \(r_i\), view the seed as \((x,y)\) over
\(\mathbb Z/2^{r_i/2}\mathbb Z\). The eight labeled
choices of the Margulis--Gabber--Galil walk~\cite{gg} are
\[
 (x\pm2y,y),\quad (x\pm(2y+1),y),\quad
 (x,y\pm2x),\quad (x,y\pm(2x+1)).
\]
The moves come in inverse pairs, so the normalized walk
matrix is symmetric. Keep the eight moves and add eight
stay-put labels, obtaining a lazy step with four uniform
label bits. The upper bound \(5\sqrt2/8\) on the nontrivial
eigenvalues of the original normalized walk becomes
\(\theta=(1+5\sqrt2/8)/2\) for the lazy step. All lazy
eigenvalues are nonnegative since the original eigenvalues
are at least \(-1\). Thus \(\theta\) bounds the norm on
mean-zero functions. Take \(20q\) lazy steps, where
\(q=\max(1,\lceil\log(1/\lambda)\rceil)\). Since
\(\theta<19/20\) and \((19/20)^{20}<1/2\), the powered
walk has norm at most \(2^{-q}\le\lambda\) on that
subspace. Repetitions and loops count by their labels
throughout. The powered matrix stays symmetric and
preserves the uniform law.

Each level adds \(80q\) bits. Thus \(r_i=2+80qi\)
is even and the final seed length is
\(O(1+h\log(2/\lambda))\). Each lazy step uses modular
addition and subtraction on the two halves of the current
seed. To compute one output bit, follow the unique path
given by its binary index in the recursion tree. At each
level split the current seed into \(u,a\). On a left step
keep \(u\), and on a right step compute \(H_i(u,a)\) by
applying the labeled moves in order. Drop the label block
after this step. This uses \(O(r_h+\log(2T))\) workspace
and polynomial time in these lengths. At \(T=1\), the
path has length zero and the evaluator just reads the fair
base bit. In general, pad the program by identity layers to
length \(N\) and use the first \(T\) output bits.

\paragraph{Error for permutation programs.}
For \(0<\eta\le1\), take \(\lambda\le\eta/(32w^3)\).
The proof of \cite[Theorem 3.1]{cdg} applies to this
two-bit initialization. The assumptions on the coupling
in their Proposition~3.4 are uniform marginals for the two
seeds and the norm bound for the neighbor operator. In their
Proposition~3.5, the induction starts with equality of
the pseudorandom and uniform one-bit transition averages.
Both properties hold here. Thus the bound applies with
loops and repeated neighbor labels counted by the
normalized walk and with the extra seed bit at the base.
It gives error at most \(\eta\) for every accepting set
and start state of a width-\(w\) permutation program,
with seed length
\(O(\log(2T)(\log(2w)+\log(2/\eta)))\).
Because the test can have any accepting set, its terminal
laws \(\nu,\nu'\) have total variation distance at most
\(\eta\). Therefore any complex terminal readout \(g\) of
modulus at most one has discrepancy at most
\(\sum_v|\nu(v)-\nu'(v)|\le2\eta\).

\paragraph{Error for arbitrary transition maps.}
For an arbitrary width-\(w\) program and fixed start state
at a split, let \(f_v\) indicate that the left half ends
at the intermediate state \(v\), and let \(g_v\) indicate
that the right half accepts when started at \(v\).
For either joint distribution of the two seeds,
acceptance is the sum over \(v\) of the means of
\(f_v(u)g_v(u')\). Replacing independent seeds by a
uniform seed and its neighbor changes the \(v\)-th mean by
\(\langle f_v-\E f_v,P(g_v-\E g_v)\rangle\),
where \(P\) is the normalized neighbor operator and the
inner product is uniform. Its absolute value is at most
\(\lambda\) because \(P\) has mean-zero norm at most \(\lambda\)
and the centered indicators each have norm at most one.
Summing over \(v\) gives a change at most \(w\lambda\).

With independent half seeds, replace one half at a time
by fair bits. When replacing the left half, fix the right
tape, which specifies the accepting set of intermediate
states. When replacing the right half, fix the left tape,
which specifies the start state at the split. Each change
costs at most the maximum error for a half-program. Thus
the worst error \(e_i\) at height \(i\) obeys
\(e_0=0\) and \(e_{i+1}\le2e_i+w\lambda\). This gives
\(e_h\le(N-1)w\lambda\). Taking \(\lambda\le\eta/(wN)\)
suffices for error \(\eta\) and gives seed length
\(O(1+\log(2T)\log(2Tw/\eta))\).
In either error bound, the evaluator may choose \(\lambda\) as
the largest dyadic value at most the required threshold.
For the dyadic accuracies used here, its exponent is computed
from the integer accuracy parameter and \(w,N\).

\subsection{Permutation readouts with polynomial phases}\label{app:mixed}

\begin{proof}[Proof of Lemma~\ref{lem:mixed}]
We use the translated-difference argument of Viola~\cite{viola}
with a permutation program as the base case. Write
\(\mathcal F(w,j)\) for the class from Lemma~\ref{lem:mixed}
with degree bound \(j\). Translating the input by a fixed tape
preserves the class, since a translation swaps the bit choices
at some layers and preserves polynomial degree. For \(j\ge1\)
and \(f\in\mathcal F(w,j)\), define
\(D_{a,b}(x)=f(x\oplus a)\overline{f(x\oplus b)}\) for
fixed tapes \(a,b\). Then \(D_{a,b}\in\mathcal F(w^2,j-1)\).
The product program tracks the two states, with bijective
updates on their ordered pair and a bounded terminal readout.
Its phase has exponent \(P(x\oplus a)+P(x\oplus b)\) over
\(\F_2\). The degree-\(j\) terms of the two translated
polynomials agree and cancel, leaving degree at most \(j-1\).

\paragraph{One degree-increase step.}
Suppose \(W\) fools \(\mathcal F(w^2,j-1)\) to error
\(0<e\le1\). Let \(Y,Y'\) be independent draws from the same
\(\gamma\)-biased distribution, independent of \(W\).
Put \(V=W\oplus Y\) and \(m=\E f(\U_T)\).
Cauchy--Schwarz, followed by the guarantee for \(D_{a,b}\)
at each fixed \(a,b\), yields
\begin{align*}
 |\E f(V)|^2
 &\le \E_W\big|\E_Y f(W\oplus Y)\big|^2\\
 &= \E_{W,Y,Y'} D_{Y,Y'}(W)\\
 &\le \E_{\U_T,Y,Y'} D_{Y,Y'}(\U_T)+e
 \le |m|^2+\gamma^2+e .
\end{align*}
The two expectations of \(D_{Y,Y'}\) here are real, since
each can be written as an expected squared modulus by
conditioning on the base tape. In the uniform-base expectation,
Fourier orthogonality keeps only matching characters, giving
\(\sum_a|\widehat f(a)|^2|\E\chi_a(Y)|^2\).
The constant term is \(|m|^2\). For every other term the
factor from \(Y\) is at most \(\gamma^2\), and the squared
coefficients sum to at most one because \(|f|\le1\).

If \(|m|\le\sqrt e\), the displayed estimate and the
triangle inequality give
\[
 |\E f(V)-m|\le\sqrt{2e+\gamma^2}+\sqrt e
 \le 3\sqrt e+\gamma .
\]
If \(|m|>\sqrt e\), use the fact that \(V\) still fools
\(\mathcal F(w^2,j-1)\) to error \(e\). Indeed, conditional
on \(Y\), a test of \(V\) is a translate of a test of \(W\),
with the same uniform expectation. Now compare \(V\) and
\(\U_T\) on \(D_{0,u}\), averaging over a fresh uniform
tape \(u\). For each \(z\),
\(\E_uD_{0,u}(z)=f(z)\overline m\), so the comparison gives
\(|(\E f(V)-m)\overline m|\le e\). The discrepancy is then
at most \(e/|m|\le\sqrt e\).

\paragraph{Iteration and seed length.}
Let \(\zeta_0=2^{-\lceil\log(1/\zeta)\rceil}\),
\(e_0=(\zeta_0/32)^{2^d}\), and \(w_j=w^{2^{d-j}}\)
for \(0\le j\le d\). Begin with a tape \(W_0\) for
\(\mathcal F(w_0,0)\) of error at most \(e_0\), using the
preceding permutation bound with \(\eta=e_0/2\) for
complex readouts. If \(w=1\), the degree-zero tests are
constant, so take \(W_0\) to be the zero tape.
For \(1\le j\le d\), set \(W_j=W_{j-1}\oplus Y_j\),
with independent \(e_0\)-biased tapes \(Y_j\), also
independent of \(W_0\). Since \(w_{j-1}=w_j^2\), the
degree-increase step bounds the error on \(\mathcal F(w_j,j)\)
by \(e_j=4\sqrt{e_{j-1}}\). The recurrence stays between
\(e_0\) and \(1\) for these steps. Explicitly,
\(e_j=4^{2(1-2^{-j})}e_0^{2^{-j}}\le16e_0^{2^{-j}}
\le\zeta_0/2\) for \(0\le j\le d\). In particular the
added tape's bias \(e_0\) is at most \(\sqrt{e_{j-1}}\),
as required for the recurrence, and \(e_d<\zeta\).

The INW base tape uses
\(O(\log(2T)(\log(2w_0)+\log(2/e_0)))\) seed bits.
Each added tape uses \(O(\log(2T)+\log(1/e_0))\) bits
by Lemma~\ref{lem:trace}. Substituting \(w_0,e_0\) and
using fixed \(d\) gives the seed bound in
Lemma~\ref{lem:mixed}, with the additive bound when
\(w=1\). To compute one coordinate of \(W_d\), evaluate
that coordinate on each seed block in turn and add the
answers over \(\F_2\). The preceding evaluators give
polynomial time and workspace linear in the total seed
length plus \(\log(2T)\).
\end{proof}

\end{document}